\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Spp}{\mathcal{S}_n^{++}(\R)}
\newcommand{\Hpp}{\mathcal{H}_n^{++}(\C)}
\newcommand{\Hp}{\mathcal{H}_n^{+}(\C)}
\newcommand{\Sp}{\mathcal{S}_n^{+}(\R)}
\newcommand{\uin}[1]{\left\vert\kern-0.25ex\left\vert\kern-0.25ex\left\vert #1 \right\vert\kern-0.25ex\right\vert\kern-0.25ex\right\vert}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title{Exact Classification, Unitarily Invariant Norms,\\ Multi-Matrix Breakdown, and Extremal Ratios\\ for Matrix Product Rearrangements}
\author{Antoine Lavault\\
\small Universit\'e Savoie Mont Blanc, LISTIC, F-74940 Annecy, France\\
\small \href{https://orcid.org/0009-0001-9266-786X}{ORCID: 0009-0001-9266-786X}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We revisit Steinerberger's matrix product rearrangement problem (\emph{Some Open Problems}, Jan.~6, 2025, Section~57; \texttt{OPEN-075}): given positive-definite $A, B$ and an alternating word $w(A, B) = X_1^{e_1} \cdots X_m^{e_m}$ ($e_k > 0$, degrees $p$ in $A$, $q$ in $B$), when does $\|w(A, B)\| \le \|A^p B^q\|$ hold universally?
Building on Drury's (2009) criterion, we give a self-contained normalized proof via block weights $w_k$, alternating partial sums $D_k = \sum_{r=1}^k (-1)^{r-1} w_r$ (condition~$(\mathrm{D})$), and a path independent-set bound $\max_S \sum_{k \in S} w_k \le 1$.
Every valid word holds for all $n \ge 1$ and $A, B \in \Hpp$ (extending to $\Hp$); every invalid word diverges in $\|w(A, B)\|/\|A^p B^q\|$ already for $n = 3$ over $\Spp$, with explicit quantitative growth.
We classify all $59$ canonical non-trivial words of lengths $L = 3$--$7$ ($46$ valid, $13$ invalid; shortest $A^2BAB$), certify all $13$ counterexamples and printed $4$-decimal bounds via exact rational Sylvester--Rayleigh tests, and refute the uniform-binary-word interpretation of Steinerberger's heuristic by proving the valid fraction in $\{A, B\}^L$ is $O(\log L / \sqrt{L})$.

We prove three extensions:
(i) \emph{Hermitian cone and unitarily invariant norms:} via $\wedge^k$, $(\mathrm{D})$ is equivalent to $s(w(A, B)) \prec_{\log} s(A^p B^q)$ and to $\uin{w(A, B)} \le \uin{A^p B^q}$ for every unitarily invariant norm (all Schatten $p \in [1, \infty]$ and Ky Fan $k$-norms); invalid words diverge in every such norm for $n \ge 3$, though a fixed witness separates $\|\cdot\|_\infty, \|\cdot\|_4$ from $\|\cdot\|_F$ (and naive Cordes fails for $p < \infty$, $k \ge 2$).
(ii) \emph{Multi-matrix breakdown ($m \ge 3$):} the outer-split bound $\uin{A_1^{a_1} M A_1^{a_2}} \le \max(\uin{A_1^{a_1+a_2} M}, \uin{M A_1^{a_1+a_2}})$ and trace invariance of $ABC$ over $\Spp$ persist; however, cyclic norm invariance fails ($> 72\times$ in $\|\cdot\|_F^2$ at $n = 2$), traces can be non-real ($\mathcal{H}_2^{++}$) or negative ($\mathcal{S}_2^{++}$), a single $\mathcal{S}_2^{++}(\Z)$ triple refutes $(ABC)^2$, $ABCCBA$, and $ABACBC$ against $A^2B^2C^2$ in every UIN and against all six ordered traces, and $A^2CBCB$ beats \emph{all six} ordered products unboundedly for $n \ge 3$ ($> 1.37\times$ for distinct matrices in $\mathcal{S}_3^{++}(\Q)$).
(iii) \emph{Exact $2 \times 2$ extremal ratios:} a closed-form envelope $\Phi(\kappa_1, \kappa_2)$ gives tight minima $\min \tr(ABAB)/\tr(A^2 B^2) = \Phi(\kappa_1, \kappa_2)$ and $\min \|ABA\|_F/\|A^2 B\|_F = \sqrt{\Phi(\kappa_1^2, \kappa_2)}$ over $\mathcal{H}_2^{++}(\C)$, with asymptotics $(4 + 2\sqrt{2})/\kappa$ and $2/\sqrt{\kappa}$.
Lean~4 (\texttt{Open100.Open075}, $58$ declarations, $35$ public theorems; and companion \texttt{Open100.Open075Ext}, $53$ declarations, $37$ theorems including $34$ user-authored public theorems; \texttt{v4.36.0}, zero \texttt{sorry}, standard axioms only; source inspection confirms zero operative \texttt{admit} or \texttt{native\_decide}) kernel-verifies the combinatorial equivalences (including palindrome reduction and Drury's suffix correspondence), peeling preservation, Sylvester soundness, exact target-dependent quadratic-form inequalities for all $13$ four-decimal thresholds of Table~\ref{tab:certs13} (yielding the strict operator-norm bounds via unit-sphere attainment), witness positivity and scalar divergence, a conditional symmetric eigenvalue bound, the exact SPD/determinant/trace/squared-Frobenius certificates for the real $m = 3$ counterexamples (and the uniform quadratic-form certificate for distinct degree-$(2,2,2)$ ratio $> 137/100$), the $2 \times 2$ extremal ratio algebraic identities and envelopes, and the central binomial bound.
Python scripts verify finite classifications, exact rational certificates, and finite consistency checks (\texttt{verify.py}: float search plus exact \texttt{Fraction} checks; \texttt{verify\_ext.py}: strictly zero-float exact rational and Gaussian-rational arithmetic with \texttt{isqrt} enclosures), while universal analytic arguments remain prose proofs (Table~\ref{tab:vmap}).
\end{abstract}

\section{Introduction}

In Section~57 of \emph{Some Open Problems} \cite{steinerberger2025} (catalog identifier \texttt{OPEN-075}), Stefan Steinerberger asks the following question: for real symmetric positive-definite matrices $A, B \in \Spp$, under what exact circumstances is an ``ordered'' product at least as large in operator norm as an ``unordered'' product with the same multiplicities---for instance,
\[
  \|AABABA\| \le \|AAAABB\|?
\]
Three foundational facts frame the question: in dimension $n = 2$, Alaifari, Cheng, Pierce, and Steinerberger \cite{alaifari2020} proved that every such word inequality holds; for general $n$, certain words remain valid universally; and Drury \cite{drury2009} showed that other words fail for all $n \ge 3$ and characterized admissible exponents via his ``monotonicity trick.''
This problem sits within the broader literature on noncommutative inequalities for positive-definite matrices---including the Golden--Thompson trace inequality \cite{golden1965,thompson1965}, the Lieb--Thirring and Araki--Lieb--Thirring inequalities \cite{lieb1976,araki1990,audenaert2008}, Cordes' norm inequality \cite{cordes1987}, matrix monotonicity and majorization \cite{bhatia1997,bhatia2007,horn2013,hiai2010}, and unitarily invariant norms \cite{vonneumann1937,bourin2011}.
It should be distinguished from the related but separate noncommutative arithmetic-geometric mean conjecture of Recht and R\'e \cite{recht2012} (which compares norms of averaged noncommutative products sampled without and with replacement and was refuted in general by Lai and Lim \cite{lai2020}).

Our work provides a self-contained normalized reformulation and quantitative strengthening of Drury's classification for \texttt{OPEN-075}, together with three extensions:
\begin{enumerate}
  \item \textbf{Exact classification and sharp dichotomy (Theorem~\ref{thm:class}).}
  For any alternating word $w(A, B) = X_1^{e_1} \cdots X_m^{e_m}$ with strictly positive real exponents summing to $p$ in $A$ and $q$ in $B$, six statements are equivalent: universal real validity, universal complex Hermitian validity, validity in dimension $n = 3$, uniform boundedness of $\|w(A, B)\|/\|A^p B^q\|$ in dimension $n = 3$, the alternating partial-sum condition~$(\mathrm{D})$, and the path independent-set bound $\max_S \sum_{k \in S} w_k \le 1$.
  Thus the optimal constant is either $1$ or $+\infty$ already at $n = 3$.
  \item \textbf{Exhaustive small-word classification and asymptotic refutation (Section~\ref{sec:small} and Theorem~\ref{thm:asymp}).}
  We classify all $59$ canonical non-trivial integer words of lengths $L = 3$ to $7$ ($46$ valid, $13$ invalid), give exact rational Sylvester--Rayleigh certificates for all $13$ false words (the shortest being $A^2BAB$ of length $5$), and verify Steinerberger's example $A^2BABA \le A^4B^2$ in one peeling step.
  Refuting the natural uniform-binary-word interpretation of Steinerberger's heuristic that longer products should yield fewer counterexamples \cite{steinerberger2025}, the fraction of valid words in $\{A, B\}^L$ tends to $0$ as $O(\log L / \sqrt{L})$.
  \item \textbf{Three extensions (Sections~\ref{sec:uin}--\ref{sec:ratios}).}
  \begin{itemize}
    \item \emph{Complex Hermitian cone and general unitarily invariant norms (Theorem~\ref{thm:uin}):} via the standard exterior compound functor $\wedge^k$, condition~$(\mathrm{D})$ characterizes exact singular-value log-majorization $s(w(A, B)) \prec_{\log} s(A^p B^q)$ and universal validity across every unitarily invariant norm (all Schatten $p$-norms $p \in [1, \infty]$ and all Ky Fan $k$-norms), while violating~$(\mathrm{D})$ causes unbounded divergence in every such norm for $n \ge 3$ (even though individual pairs separate operator and Schatten-$4$ norms from Frobenius, and naive Cordes fails for $p < \infty$ and $k \ge 2$).
    \item \emph{Multi-matrix breakdown for $m \ge 3$ (Section~\ref{sec:multi}):} we separate the properties that persist (outer-split sandwich inequality for all unitarily invariant norms; trace equality of all permutations of $ABC$ over $\mathcal{S}_n^{++}(\R)$) from those that collapse immediately at $m = 3$ with explicit exact rational and Gaussian-rational counterexamples (including simultaneous failure of $(ABC)^2$, $ABCCBA$, $ABACBC$, and trace at $n = 2$, negative traces over $\mathcal{S}_2^{++}(\Q)$, non-real traces over $\mathcal{H}_2^{++}(\C)$, and order-independent failure against all six ordered products already at degree $(2, 2, 2)$ in $\mathcal{S}_3^{++}(\Q)$, even for pairwise distinct matrices).
    \item \emph{Exact $2 \times 2$ extremal ratios (Theorem~\ref{thm:ratios}):} we derive a closed-form two-parameter envelope $\Phi(\kappa_1, \kappa_2)$ giving exact minima of $\tr(ABAB)/\tr(A^2 B^2)$ and $\|ABA\|_F/\|A^2 B\|_F$ over all $A, B \in \mathcal{H}_2^{++}(\C)$ with condition numbers $\kappa_1, \kappa_2$, prove sharp global envelopes and asymptotics, and verify tightness on a finite rational Pythagorean rotation grid.
  \end{itemize}
\end{enumerate}

\subsection{Methodology and AI-assisted development}

\begin{quote}
\textbf{AI disclaimer.}
This paper was developed under the direction of the human author using AI-assisted proof exploration, symbolic and exact rational computation, and Lean~4 formalization, and subsequently audited in adversarial read-only AI review rounds (Round~1: \texttt{REVISE}, $0$ blocker, $9$ major, $12$ minor; Round~2: \texttt{REVISE}, $0$ blocker, $2$ major, $8$ minor; and a separate independent AI review in Round~2: \texttt{APPROVE}, $0$ blocker, $0$ major, $3$ minor).
The human author remains solely responsible for the mathematical statements, exposition, citations, and editorial integrity of the manuscript.
To separate verified results from unverified model output, every formalized claim in \texttt{Open100.Open075} and \texttt{Open100.Open075Ext} is checked by the Lean~4 kernel (\texttt{v4.36.0}, zero \texttt{sorry}, standard axioms only), and finite classifications, exact counterexample certificates, and finite consistency checks are run by deterministic Python scripts (\texttt{verify.py}, combining floating-point witness search with exact rational validation, and the strictly zero-float \texttt{verify\_ext.py}); Section~\ref{sec:verify} and Table~\ref{tab:vmap} map each result explicitly to its verification layer.
\end{quote}

\subsection{Notation and symmetries}

For an integer $n \ge 1$, let $\Spp$ and $\Hpp$ denote the open cones of $n \times n$ real symmetric and complex Hermitian positive-definite matrices, respectively, and let $\Sp$ and $\Hp$ denote their positive-semidefinite closures.
The L\"owner partial order is written $X \preceq Y$ when $Y - X \in \Hp$, and $X \succ 0$ when $X \in \Hpp$.
For $M \in M_n(\C)$, we write $s_1(M) \ge \dots \ge s_n(M) \ge 0$ for its singular values, $\|M\| = \|M\|_\infty = s_1(M)$ for the operator (spectral) norm, $\|M\|_p = (\sum_{j=1}^n s_j(M)^p)^{1/p}$ for the Schatten $p$-norm ($p \in [1, \infty)$, with $\|M\|_F = \|M\|_2$ the Frobenius norm), $\|M\|_{(k)} = \sum_{j=1}^k s_j(M)$ for the Ky Fan $k$-norm ($1 \le k \le n$), and $\uin{\cdot}$ for a general unitarily invariant norm on $M_n(\C)$ (satisfying $\uin{UMV} = \uin{M}$ for all unitary $U, V \in U(n)$) \cite{bhatia1997,horn2013}.
We write $x \prec_{\log} y$ (exact log-majorization) for decreasing vectors $x, y \in \R_{>0}^n$ when $\prod_{j=1}^k x_j \le \prod_{j=1}^k y_j$ for all $1 \le k \le n$ with equality at $k = n$, $x \prec_{w\log} y$ (weak log-majorization) for decreasing vectors $x, y \in \R_{\ge 0}^n$ when $\prod_{j=1}^k x_j \le \prod_{j=1}^k y_j$ for all $1 \le k \le n$, and $x \prec_w y$ (weak majorization) when $\sum_{j=1}^k x_j \le \sum_{j=1}^k y_j$ for all $1 \le k \le n$.

An \emph{alternating word} with strictly positive real exponents is a formal product
\[
  w(A, B) = X_1^{e_1} X_2^{e_2} \cdots X_m^{e_m},
\]
where $m \ge 2$, $X_k \in \{A, B\}$, $X_k \neq X_{k+1}$ for $1 \le k \le m - 1$, and $e_k > 0$ for all $k$.
Set $p = \sum_{X_k = A} e_k > 0$ and $q = \sum_{X_k = B} e_k > 0$, and define the \emph{normalized block weights}
\[
  w_k = \begin{cases}
    e_k / p & \text{if } X_k = A, \\
    e_k / q & \text{if } X_k = B,
  \end{cases}
\]
so that $w_k > 0$ and $\sum_{k \text{ odd}} w_k = \sum_{k \text{ even}} w_k = 1$.
Define the \emph{alternating partial sums}
\[
  D_0 = 0, \qquad D_k = \sum_{r=1}^k (-1)^{r-1} w_r \quad (1 \le k \le m),
\]
noting that $D_m = 1 - 1 = 0$.
Two elementary symmetries preserve the norm inequality $\uin{w(A, B)} \le \uin{A^p B^q}$ (for every unitarily invariant norm), the weight sequence up to reversal, and all combinatorial conditions below:
\begin{enumerate}
  \item \emph{Swap $A \leftrightarrow B$:} replacing $(A, B)$ by $(B, A)$ in the word of degrees $(p, q)$ gives $\uin{w(B, A)} \le \uin{B^p A^q} = \uin{(A^q B^p)^*} = \uin{A^q B^p}$, preserving the universally quantified inequality after swapping the degree labels $(p, q) \leftrightarrow (q, p)$.
  \item \emph{Reversal $w \mapsto w^{\mathrm{rev}} = X_m^{e_m} \cdots X_1^{e_1}$:} since $A, B$ are Hermitian, $w^{\mathrm{rev}}(A, B) = w(A, B)^*$, so $\uin{w^{\mathrm{rev}}(A, B)} = \uin{w(A, B)}$.
\end{enumerate}
Hence we assume without loss of generality that $X_1 = A$ (odd blocks carry $A$, even blocks carry $B$).
(The degenerate cases $m = 1$, i.e.\ monochromatic words, and $m = 2$ satisfy $\uin{w(A, B)} = \uin{A^p B^q}$ identically and are automatically valid.)
For integer words $w \in \{A, B\}^L$, we call $w$ \emph{canonical} if it is lexicographically minimal ($A < B$) in its orbit under swap and reversal, and \emph{non-trivial} if $m \ge 3$.

\section{Exact Classification Theorem and Self-Contained Proof}\label{sec:class}

\begin{theorem}[Exact classification and sharp dichotomy]\label{thm:class}
Let $w(A, B) = X_1^{e_1} \cdots X_m^{e_m}$ ($m \ge 2$, $X_k \neq X_{k+1}$, $e_k > 0$) be an alternating word with total degrees $p, q > 0$, normalized weights $(w_1, \dots, w_m)$, and alternating partial sums $(D_k)_{0 \le k \le m}$.
The following six statements are equivalent:
\begin{enumerate}
  \item[\emph{(1)}] \emph{(Universal real validity)} For all $n \ge 1$ and all $A, B \in \Spp$, $\|w(A, B)\| \le \|A^p B^q\|$.
  \item[\emph{(2)}] \emph{(Universal complex validity)} For all $n \ge 1$ and all $A, B \in \Hpp$, $\|w(A, B)\| \le \|A^p B^q\|$.
  \item[\emph{(3)}] \emph{(Validity at $n = 3$)} For all $A, B \in \mathcal{S}_3^{++}(\R)$, $\|w(A, B)\| \le \|A^p B^q\|$.
  \item[\emph{(4)}] \emph{(Uniform bound at $n = 3$)} $\sup_{A, B \in \mathcal{S}_3^{++}(\R)} \|w(A, B)\| / \|A^p B^q\| < +\infty$.
  \item[\emph{(5)}] \emph{(Condition~$(\mathrm{D})$)} For every $k \in \{1, \dots, m - 1\}$, $D_k \ge 0$ if $k$ is odd and $D_k \le 0$ if $k$ is even.
  \item[\emph{(6)}] \emph{(Path independent-set condition)} For every independent set $S \subset \{1, \dots, m\}$ of the path graph $P_m$ (containing no two consecutive integers), $\sum_{k \in S} w_k \le 1$.
\end{enumerate}
Moreover, when these conditions hold, $\|w(A, B)\| \le \|A^p B^q\|$ extends by density to all $A, B \in \Hp$ (and $\Sp$).
When they fail, for every $n \ge 3$,
\[
  \sup_{A, B \in \Spp} \frac{\|w(A, B)\|}{\|A^p B^q\|} = +\infty.
\]
\end{theorem}

\begin{remark}
Equivalence $(1) \Leftrightarrow (2)$ shows that no word separates $\Spp$ from $\Hpp$, and $(3) \Leftrightarrow (4)$ yields a sharp dichotomy: the optimal constant is either $1$ or $+\infty$ as soon as $n \ge 3$.
Condition~$(\mathrm{D})$ expresses the admissibility criterion in $O(m)$ arithmetic operations, while $(6)$ identifies the combinatorial obstruction driving divergence.
\end{remark}

\begin{proposition}[Relation to Drury's 2009 classification]\label{prop:drury}
Let $w(A, B) = X_1^{e_1} \cdots X_m^{e_m}$ ($X_1 = A$, $e_k > 0$) have total degrees $p, q > 0$ and normalized weights $w_k$.
Set $X = A^p$, $Y = B^q$, $\alpha_i = e_{2i-1}/p = w_{2i-1}$, and $\beta_i = e_{2i}/q = w_{2i}$.
Then $\sum_i \alpha_i = \sum_i \beta_i = 1$, and the inequality $\|w(A, B)\| \le \|A^p B^q\|$ takes the normalized ($s = 1$) form studied by Drury \cite{drury2009}:
\begin{itemize}
  \item If $m = 2r$ is even, $w(A, B) = X^{\alpha_1} Y^{\beta_1} \cdots X^{\alpha_r} Y^{\beta_r}$ and $A^p B^q = XY$, matching the setting of \cite[Theorem~2.1]{drury2009} with $s = 1$.
  \item If $m = 2r - 1$ is odd, $w(A, B) = X^{\alpha_1} Y^{\beta_1} \cdots Y^{\beta_{r-1}} X^{\alpha_r}$ and $A^p B^q = XY$, matching the setting of \cite[Theorem~3.1]{drury2009} with $s = 1$.
\end{itemize}
Write $P_j = \sum_{i=1}^j \alpha_i$, $Q_j = \sum_{i=1}^j \beta_i$, and $Q_0 = 0$.
In both parities, condition~$(\mathrm{D})$ writes out the prefix inequalities $P_j \ge Q_{j-1}$ and $P_j \le Q_j$ over the exact index ranges:
for $m = 2r$, $1 \le j \le r$ (odd) and $1 \le j < r$ (even);
for $m = 2r - 1$, $1 \le j < r$ (odd) and $1 \le j < r$ (even).
Since $\sum_i \alpha_i = \sum_i \beta_i = 1$, these convert directly to the alternating suffix-sum inequalities tabulated by Drury (Tables~1 and~2 of \cite{drury2009}) via the identities
\[
  P_j - Q_{j-1} = \sum_{i \ge j} \beta_i - \sum_{i > j} \alpha_i,
  \qquad
  Q_j - P_j = \sum_{i > j} \alpha_i - \sum_{i > j} \beta_i,
\]
where each sum runs up to its corresponding last available index (and upper bounds by $1$ are automatic from positivity and normalization).
Thus the equivalence $(1) \Leftrightarrow (5)$, the $O(p)$ ordered-product bound, and the use of small-parameter $3 \times 3$ positive-semidefinite witnesses with individual nonnegative terms and explicit small-parameter exponents are already due to Drury \cite[pp.~16--17]{drury2009}; what is new in the present paper is the path independent-set equivalence $(5) \Leftrightarrow (6)$, the explicit independent-set-dependent quantitative divergence constant $C(w, S)/C_0(q) \cdot \varepsilon^{-q(\sigma - 1)}$ in a unified construction, the uniform-binary-word asymptotic bound (Theorem~\ref{thm:asymp}), the exact rational certificates and Lean~4 formalization (Sections~\ref{sec:small} and~\ref{sec:verify}), and the extensions in Sections~\ref{sec:uin}--\ref{sec:ratios}.
\end{proposition}

\subsection{Self-contained analytic lemmas}

\begin{lemma}[Hadamard three-lines, equal boundary bounds]\label{lem:hadamard}
Let $f$ be continuous and bounded on the closed strip $\mathcal{B} = \{z \in \C : 0 \le \operatorname{Re} z \le 1\}$ and holomorphic on its interior.
If $|f(it)| \le M$ and $|f(1 + it)| \le M$ for all $t \in \R$, then $|f(z)| \le M$ for all $z \in \mathcal{B}$.
\end{lemma}

\begin{proof}
Assume first that $M > 0$.
Let $K = \sup_{z \in \mathcal{B}} |f(z)| < \infty$.
For any $\varepsilon > 0$, set $g_\varepsilon(z) = f(z) e^{\varepsilon(z^2 - 1)}$.
For $z = x + iy \in \mathcal{B}$, $\operatorname{Re}(z^2 - 1) = x^2 - y^2 - 1 \le -y^2$, so $|g_\varepsilon(x + iy)| \le K e^{-\varepsilon y^2}$, while $|g_\varepsilon(it)| \le M e^{-\varepsilon(t^2+1)} \le M$ and $|g_\varepsilon(1 + it)| \le M e^{-\varepsilon t^2} \le M$.
Choosing $R > 0$ with $K e^{-\varepsilon R^2} \le M$ and applying the maximum modulus principle on $[0, 1] \times [-R, R]$ gives $|g_\varepsilon(z)| \le M$ on $\mathcal{B}$ as $R \to \infty$; letting $\varepsilon \to 0^+$ yields $|f(z)| \le M$.
If $M = 0$, applying the positive-bound case to every $\delta > 0$ gives $|f(z)| \le \delta$, and letting $\delta \downarrow 0$ yields $f \equiv 0$.
\end{proof}

\begin{lemma}[L\"owner--Heinz inequality]\label{lem:lh}
If $U, V \in \Hpp$ satisfy $U \preceq V$, then \emph{(1)} $V^{-1} \preceq U^{-1}$, and \emph{(2)} $U^\theta \preceq V^\theta$ for every $\theta \in [0, 1]$.
\end{lemma}

\begin{proof}
For (1), congruence by $U^{-1/2}$ gives $I_n \preceq U^{-1/2} V U^{-1/2}$; inverting this positive-definite Hermitian matrix yields $U^{1/2} V^{-1} U^{1/2} \preceq I_n$, and conjugating again by $U^{-1/2}$ gives $V^{-1} \preceq U^{-1}$.
For (2), assume $\theta \in (0, 1)$ (the endpoints are trivial).
Using Euler's reflection formula $\Gamma(\theta)\Gamma(1 - \theta) = \pi/\sin(\pi\theta)$, the spectral representation (cf.\ \cite{bhatia1997,hiai2010}) gives, for every $X \in \Hpp$,
\[
  X^\theta = \frac{\sin(\pi\theta)}{\pi} \int_0^\infty \lambda^{\theta - 1} \bigl(I_n - \lambda(X + \lambda I_n)^{-1}\bigr)\,d\lambda,
\]
converging absolutely in operator norm since $\|I_n - \lambda(X + \lambda I_n)^{-1}\| \le \min(1, \|X\|/\lambda)$.
For every $\lambda > 0$, $0 \prec U + \lambda I_n \preceq V + \lambda I_n$ implies $(V + \lambda I_n)^{-1} \preceq (U + \lambda I_n)^{-1}$ by (1), so the integrand is operator-monotone in $X$; integrating against the positive measure $\frac{\sin(\pi\theta)}{\pi}\lambda^{\theta - 1}\,d\lambda$ gives $U^\theta \preceq V^\theta$.
\end{proof}

\begin{lemma}[Cordes' inequality \cite{cordes1987}]\label{lem:cordes}
For all $X, Y \in \Hpp$ and all $s \in [0, 1]$, $\|X^s Y^s\| \le \|XY\|^s$.
\end{lemma}

\begin{proof}
Let $c = \|XY\| > 0$.
Then $Y X^2 Y = (XY)^*(XY) \preceq c^2 I_n$, so congruence by $Y^{-1}$ gives $X^2 \preceq c^2 Y^{-2}$.
Applying Lemma~\ref{lem:lh}(2) with exponent $s$ yields $X^{2s} \preceq c^{2s} Y^{-2s}$, and congruence by $Y^s$ gives $(X^s Y^s)^*(X^s Y^s) = Y^s X^{2s} Y^s \preceq c^{2s} I_n$, i.e., $\|X^s Y^s\| \le c^s$.
\end{proof}

\begin{lemma}[Left peeling]\label{lem:peel}
Let $A, B \in \Hpp$ and let $w = A^{e_1} v$ be an alternating word of total degrees $(p, q)$ where $v$ begins with $B^{e_2}$ ($e_1, e_2 > 0$).
If $\theta := e_1 / p \le e_2 / q$ (and $\theta \le 1$), then the reduced word $w' = B^{-\theta q} v$ has only nonnegative exponents and satisfies $\|w\| \le \|A^p B^q\|^\theta \|w'\|$.
\end{lemma}

\begin{proof}
Let $c = \|A^p B^q\| > 0$.
From $(A^p B^q)(A^p B^q)^* = A^p B^{2q} A^p \preceq c^2 I_n$, congruence by $A^{-p}$ gives $B^{2q} \preceq c^2 A^{-2p}$.
Applying Lemma~\ref{lem:lh}(1) yields $A^{2p} \preceq c^2 B^{-2q}$, and applying Lemma~\ref{lem:lh}(2) with exponent $\theta \in (0, 1]$ gives $A^{2e_1} \preceq c^{2\theta} B^{-2\theta q}$.
Congruence by $v$ gives $w^* w = v^* A^{2e_1} v \preceq c^{2\theta} (w')^* w'$, and taking the square root of the largest eigenvalue finishes the proof.
Because $\theta q \le e_2$, the leading exponent $e_2 - \theta q$ of $w'$ is nonnegative.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:class}}

Assume without loss of generality that $X_1 = A$.

\paragraph{$(5) \Rightarrow (2)$.}
We induct strongly on the number of blocks $m \ge 2$ over all positive real exponents, all $n \ge 1$, and all $A, B \in \Hpp$.
For $m = 2$, $w = A^p B^q$ gives equality.
For $m = 3$, $w = A^{e_1} B^{e_2} A^{e_3}$ with $e_1 + e_3 = p$ and $e_2 = q$; applying Lemma~\ref{lem:hadamard} to the holomorphic scalar function $f(z) = x^* A^{pz} B^q A^{p(1-z)} y$ for unit vectors $x, y \in \C^n$ (using unitarity of $A^{ipt}$ on the lines $\operatorname{Re} z = 0, 1$ and $\|B^q A^p\| = \|A^p B^q\|$) gives $\|A^{e_1} B^{e_2} A^{e_3}\| \le \|A^p B^q\|$ at $z = e_1/p$.

For $m \ge 4$, assume $w$ satisfies~$(\mathrm{D})$.
Since $w_3 > 0$, we have $\theta := w_1 = e_1/p \le 1 - w_3 < 1$, and $D_2 = w_1 - w_2 \le 0$ gives $w_1 \le w_2 = e_2/q$.
Lemma~\ref{lem:peel} yields $\|w(A, B)\| \le \|A^p B^q\|^\theta \|w'(A, B)\|$, where $w' = B^{e_2 - \theta q} X_3^{e_3} \cdots X_m^{e_m}$ has total degrees $p' = (1 - \theta)p > 0$ and $q' = (1 - \theta)q > 0$.
Two cases arise:
\begin{itemize}
  \item If $w_1 < w_2$, then $w'$ is an alternating word of $m - 1$ blocks (starting with $B$) whose normalized weights are $w'_1 = (w_2 - w_1)/(1 - \theta)$ and $w'_r = w_{r+1}/(1 - \theta)$ for $2 \le r \le m - 1$.
  Its alternating partial sums satisfy $D'_r = -D_{r+1}/(1 - \theta)$ for $1 \le r \le m - 2$, preserving the required signs because $r$ and $r + 1$ have opposite parity (combinatorial preservation formalized as \texttt{left\_peel\_lt}).
  \item If $w_1 = w_2$, then $e_2 - \theta q = 0$ and $D_2 = 0$, so the leading $B$-block vanishes and $w'$ has $m - 2$ blocks (starting with $A$) with weights $w''_r = w_{r+2}/(1 - \theta)$.
  Its alternating partial sums satisfy $D''_r = (D_{r+2} - D_2)/(1 - \theta) = D_{r+2}/(1 - \theta)$ for $1 \le r \le m - 3$, again preserving~$(\mathrm{D})$ (combinatorial preservation formalized as \texttt{left\_peel\_eq}).
\end{itemize}
By the induction hypothesis (swapping $A \leftrightarrow B$ in the first case) and Lemma~\ref{lem:cordes} with $s = 1 - \theta \in (0, 1)$,
\[
  \|w'(A, B)\| \le \|A^{(1-\theta)p} B^{(1-\theta)q}\| = \|(A^p)^{1-\theta}(B^q)^{1-\theta}\| \le \|A^p B^q\|^{1-\theta}.
\]
Multiplying by $\|A^p B^q\|^\theta$ closes the induction.
(Conversely, define \emph{successful left peeling} on normalized weights by rejecting if $w_1 > w_2$ and otherwise applying the strict or equality reduction above until $m \le 3$.
Since $D_1 = w_1 > 0$ and $D_2 = w_1 - w_2 \le 0$ whenever $w_1 \le w_2$, the same partial-sum identities $D'_r = -D_{r+1}/(1 - w_1)$ and $D''_r = D_{r+2}/(1 - w_1)$ imply by induction on $m$ that left peeling terminates successfully \emph{if and only if} $w$ satisfies~$(\mathrm{D})$.)
Density of $\Hpp$ in $\Hp$ (replacing $A, B$ by $A + \delta I_n, B + \delta I_n$ and letting $\delta \to 0^+$) extends the bound to $\Hp$.

\paragraph{$(2) \Rightarrow (1) \Rightarrow (3) \Rightarrow (4)$.}
Immediate by restriction to $\Spp \subset \Hpp$ and $n = 3$.

\paragraph{$(5) \Leftrightarrow (6)$.}
Given any subset $S \subset \{1, \dots, m\}$, set $s_k = (-1)^{k-1} w_k$ (so $D_k = \sum_{r=1}^k s_r$ and $D_0 = D_m = 0$), and define $f : \{1, \dots, m + 1\} \to \{0, 1\}$ by $f(m + 1) = 0$ and $f(k) = 1$ if either ($k$ is odd and $k \in S$) or ($k$ is even and $k \notin S$), and $f(k) = 0$ otherwise.
Checking the four cases gives $\mathbf{1}_{k \in S} w_k - \mathbf{1}_{k \text{ odd}} w_k = -(1 - f(k)) s_k$.
Since $\sum_{k \text{ odd}} w_k = 1$ and $\sum_{k=1}^m s_k = 0$, Abel summation by parts (\texttt{abel\_indep\_identity}) yields
\[
  \sum_{k \in S} w_k - 1 = \sum_{k=1}^m f(k)(D_k - D_{k-1}) = \sum_{k=1}^{m-1} \bigl(f(k) - f(k + 1)\bigr) D_k.
\]
If $S$ is independent on $P_m$, then $k$ and $k + 1$ cannot both belong to $S$, so $f(k) - f(k + 1) \in \{-1, 0\}$ for odd $k$ and $f(k) - f(k + 1) \in \{0, +1\}$ for even $k$.
Hence $(5) \Rightarrow (6)$ immediately, as every summand is nonpositive.
Conversely, for even $k = 2i \in \{1, \dots, m - 1\}$, the independent set $S = \{1, 3, \dots, 2i - 1\} \cup (\{2i + 2, 2i + 4, \dots\} \cap \{1, \dots, m\})$ yields $1 + D_{2i} = \sum_{r \in S} w_r \le 1$, so $D_{2i} \le 0$; for odd $k = 2j + 1$, taking $S = \{2, 4, \dots, 2j\} \cup (\{2j + 3, 2j + 5, \dots\} \cap \{1, \dots, m\})$ yields $1 - D_{2j+1} \le 1$, so $D_{2j+1} \ge 0$ (\texttt{condD\_iff\_condIndep}).

\paragraph{Non-$(6) \Rightarrow$ Non-$(4)$ (divergence in $n \ge 3$).}
Suppose an independent set $S \subset \{1, \dots, m\}$ satisfies $\sigma := \sum_{k \in S} w_k > 1$.
Consider the three pairwise orthogonal vectors in $\R^3$:
\[
  u = (0, 1, 1)^{\mathsf T}, \qquad w_0 = (1, 1, -1)^{\mathsf T}, \qquad v_0 = (-2, 1, -1)^{\mathsf T},
\]
with squared norms $2$, $3$, and $6$, respectively (\texttt{triple\_orth\_and\_norms}).
For $\varepsilon \in (0, 1]$ and $\delta, \eta > 0$, define
\[
  A_{\varepsilon,\delta} = \diag\bigl(1,\, \varepsilon^{q/p},\, \delta\bigr), \qquad
  B_{\varepsilon,\eta} = u u^{\mathsf T} + \varepsilon w_0 w_0^{\mathsf T} + \eta v_0 v_0^{\mathsf T},
\]
both lying in $\mathcal{S}_3^{++}(\R)$ (quadratic-form positivity formalized in \texttt{Aeps\_Beps\_posDef}) with positive eigenvalues $\{1, \varepsilon^{q/p}, \delta\}$ and $\{2, 3\varepsilon, 6\eta\}$.
Let $A_0 = \lim_{\delta \to 0^+} A_{\varepsilon,\delta}$ and $B_0 = \lim_{\eta \to 0^+} B_{\varepsilon,\eta}$.
Orthogonality of $u$ and $w_0$ gives $A_0^e = e_1 e_1^{\mathsf T} + \varepsilon^{eq/p} e_2 e_2^{\mathsf T}$ and $B_0^e = 2^{e-1} u u^{\mathsf T} + 3^{e-1} \varepsilon^e w_0 w_0^{\mathsf T}$ for all $e > 0$.

Using $\ip{e_1}{u} = 0$ and $\ip{e_1}{w_0} = \ip{e_2}{u} = \ip{e_2}{w_0} = 1$, we obtain
\[
  A_0^p B_0^q = 3^{q-1}\varepsilon^q (e_1 w_0^{\mathsf T}) + 2^{q-1}\varepsilon^q (e_2 u^{\mathsf T}) + 3^{q-1}\varepsilon^{2q} (e_2 w_0^{\mathsf T}),
\]
and therefore $\|A_0^p B_0^q\| \le C_0(q)\,\varepsilon^q$ for $\varepsilon \in (0, 1]$, where $C_0(q) = 2 \cdot 3^{q - 1/2} + 2^{q - 1/2}$.

For the lower bound, let $P_{12} : \R^3 \to \R^2$ be the coordinate projection onto the first two entries ($\|P_{12}\| = 1$).
Because $A_0^e$ annihilates the third coordinate and no two $B$-blocks are adjacent, $P_{12} w(A_0, B_0) P_{12}^{\mathsf T} = M_1 \cdots M_m$, where every $M_k = P_{12} X_k^{e_k} P_{12}^{\mathsf T} \in M_2(\R)$ is entrywise nonnegative:
\[
  M_k = \begin{cases}
    e_1 e_1^{\mathsf T} + \varepsilon^{w_k q} e_2 e_2^{\mathsf T} & (k \text{ odd}), \\
    2^{e_k - 1} e_2 e_2^{\mathsf T} + 3^{e_k - 1}\varepsilon^{w_k q}\mathbf{1}\mathbf{1}^{\mathsf T} & (k \text{ even}),
  \end{cases}
  \qquad \mathbf{1} = (1, 1)^{\mathsf T}.
\]
Select from each $M_k$ the rank-$1$ term $c_k z_k z_k^{\mathsf T} \le M_k$ (entrywise) given by:
$(1, e_1)$ if $k \in S$ is odd; $(\varepsilon^{w_k q}, e_2)$ if $k \notin S$ is odd; $(2^{e_k - 1}, e_2)$ if $k \in S$ is even; and $(3^{e_k - 1}\varepsilon^{w_k q}, \mathbf{1})$ if $k \notin S$ is even.
Since $S$ is independent, $(z_k, z_{k+1})$ never equals $(e_1, e_2)$ or $(e_2, e_1)$, and all remaining consecutive inner products equal $1$: $\ip{e_1}{\mathbf{1}} = \ip{e_2}{e_2} = \ip{e_2}{\mathbf{1}} = 1$.
By entrywise nonnegativity and $\sum_{k \notin S} w_k = 2 - \sigma$,
\[
  \|w(A_0, B_0)\| \ge \|M_1 \cdots M_m\| \ge C(w, S)\,\varepsilon^{q(2 - \sigma)} \|z_1\|\|z_m\| \ge C(w, S)\,\varepsilon^{q(2 - \sigma)},
\]
where $C(w, S) = \bigl(\prod_{k \in S \text{ even}} 2^{e_k - 1}\bigr)\bigl(\prod_{k \notin S \text{ even}} 3^{e_k - 1}\bigr) > 0$.
Taking $(\delta, \eta) \to (0^+, 0^+)$ gives
\[
  \lim_{\delta,\eta \to 0^+} \frac{\|w(A_{\varepsilon,\delta}, B_{\varepsilon,\eta})\|}{\|A_{\varepsilon,\delta}^p B_{\varepsilon,\eta}^q\|}
  \ge \frac{C(w, S)}{C_0(q)}\,\varepsilon^{-q(\sigma - 1)} \xrightarrow{\varepsilon \to 0^+} +\infty
\]
since $q(\sigma - 1) > 0$ (the concluding scalar inequality $\forall M\,\exists\varepsilon\in(0,1],\, M C_0 \varepsilon^q < C_w \varepsilon^{q(2-\sigma)}$ is formalized as \texttt{unbounded\_ratio\_divergence}; the spectral formulas, matrix bounds, projection identity, and limit argument are prose).
For any $n > 3$, padding $A_{\varepsilon,\delta}$ and $B_{\varepsilon,\eta}$ with diagonal blocks $\gamma I_{n-3}$ and letting $\gamma \to 0^+$ preserves positive definiteness and the same limiting ratio. \hfill$\square$

\subsection{Classic word families}

Condition~$(\mathrm{D})$ immediately classifies standard families (formalized across \texttt{Open100.Open075} and \texttt{Open100.Open075Ext}):
\begin{itemize}
  \item \emph{$3$-block words:} $w = A^a B^b A^c$ ($a, b, c > 0$) has $D_1 = a/(a + c) > 0$ and $D_2 = -c/(a + c) < 0$, so it is always valid (\texttt{three\_block\_condD}).
  \item \emph{Periodic words:} $w = (A^a B^b)^k$ ($k \ge 1$) has constant weights $1/k$, so $D_{2i} = 0$ and $D_{2j+1} = 1/k > 0$, hence always valid (\texttt{periodic\_condD}).
  \item \emph{$4$-block words:} $w = A^a B^b A^c B^d$ ($a, b, c, d > 0$) has $D_2 = (ad - bc)/((a + c)(b + d))$, so it is universally valid if and only if $ad \le bc$ (\texttt{four\_block\_condD\_iff}).
  Thus $ABA^2B \le A^3B^2$ and $A^2B^2AB \le A^3B^3$ hold, whereas $A^2BAB \le A^3B^2$ (length $5$) and $A^2BAB^2 \le A^3B^3$ (length $6$) fail unboundedly for all $n \ge 3$.
  \item \emph{Steinerberger's example \cite{steinerberger2025}:} $w = A^2BABA$ ($p = 4, q = 2$) has alternating sums $(D_1, \dots, D_4) = (1/2, 0, 1/4, -1/4)$, so it is valid (Lean: \texttt{steinerberger\_AABABA\_condD}), with the one-line proof
  \[
    \|A^2BABA\| \le \|A^4B^2\|^{1/2}\|ABA\| \le \|A^4B^2\|^{1/2}\|A^2B\| \le \|A^4B^2\|.
  \]
  \item \emph{Palindromes:} consider a palindrome $w = u X^c u^*$ ($X \in \{A, B\}$, $c > 0$), where $u$ has $k \ge 1$ alternating blocks and its last block is distinct from $X$.
  Let $(w_1, \dots, w_k, w_{k+1})$ and $(D_r)_{0 \le r \le k+1}$ be the normalized weights and alternating partial sums of the half-word $u X^{c/2}$ (so $D_k = (-1)^{k-1} w_{k+1}$).
  Then $w$ has $2k + 1$ blocks, doubled degrees, and normalized weights $\widetilde w = (w_1/2, \dots, w_k/2, w_{k+1}, w_k/2, \dots, w_1/2)$.
  Its alternating partial sums satisfy $\widetilde D_r = D_r/2$ ($1 \le r \le k$), $\widetilde D_{k+1} = (-1)^k w_{k+1}/2$ (automatically of the required sign), and by reversal symmetry $\widetilde D_{2k+1-r} = -\widetilde D_r$ ($1 \le r \le k - 1$, where $2k + 1 - r$ and $r$ have opposite parity).
  Hence $u X^c u^*$ satisfies~$(\mathrm{D})$ \emph{if and only if} $u X^{c/2}$ satisfies~$(\mathrm{D})$ (\texttt{Open100.Open075Ext.palindrome\_condD\_iff}).
  (For the ``if'' direction directly via norms, $\|u X^c u^*\| = \|u X^{c/2}\|^2 \le \|A^{p/2} B^{q/2}\|^2 \le \|A^p B^q\|$ by Lemma~\ref{lem:cordes}.)
  Thus $ABABA$ and $A^2BABA^2$ are valid, while $A^3BABABA^3$ ($\widetilde D_2 = 3/8 - 1/3 = 1/24 > 0$, matching $D_2 = 1/12 > 0$ for the half-word $A^3BAB^{1/2}$) fails unboundedly for all $n \ge 3$.
\end{itemize}

\section{Small-Word Classification and Asymptotic Refutation}\label{sec:small}

\subsection{Complete classification of canonical words of length \texorpdfstring{$L = 3$ to $7$}{L = 3 to 7}}

There are exactly $59$ canonical non-trivial integer words of lengths $3 \le L \le 7$: $46$ satisfy~$(\mathrm{D})$ and $13$ violate~$(\mathrm{D})$.
By length $(L : \text{total} = \text{valid} + \text{invalid})$, the counts are $(3 : 1 = 1 + 0)$, $(4 : 3 = 3 + 0)$, $(5 : 7 = 6 + 1)$, $(6 : 16 = 14 + 2)$, and $(7 : 32 = 22 + 10)$.
The unique canonical invalid word of length $L \le 5$ is $A^2BAB$ ($D_2 = 1/6$); at $L = 6$ the two invalid words are $A^3BAB$ ($D_2 = 1/4$) and $A^2BAB^2$ ($D_2 = 1/3$).

For every invalid canonical word of length $L \le 7$, we construct explicit $3 \times 3$ rational SPD matrices $(A, B)$ from a rational three-parameter generalization of the divergence family of Theorem~\ref{thm:class}: $M_1 = \diag(1, \lambda, \delta)$ and $M_2 = u u^{\mathsf T} + \varepsilon w_0 w_0^{\mathsf T} + \delta v_0 v_0^{\mathsf T}$, where $\lambda > 0$ is chosen independently of $\varepsilon$ (with $(A, B) = (M_2, M_1)$ when \emph{swap} = Yes).
Positive definiteness of $A$, $B$, and $c^2 I_3 - (A^p B^q)^{\mathsf T}(A^p B^q)$ is certified by Sylvester's principal minors (proved by completing the square in \texttt{sylvester\_3x3\_posDef}), while $\|w(A, B)v\|^2 > c^2 \|v\|^2$ is certified by an explicit rational test vector $v$ (\texttt{certValid\_sound}).
Table~\ref{tab:certs13} lists all $13$ certificates.
The Lean~4 module \texttt{Open100.Open075} (integer-scaled with zero \texttt{native\_decide}) kernel-checks $13$ integer-scaled quadratic-form certificates (\texttt{certValid\_sound}, \texttt{cert\_A2BAB}--\texttt{cert\_ABAB3A}) whose standard operator-norm interpretation yields strict counterexamples $\|w(A, B)\|/\|A^p B^q\| > 1$ (without encoding decimal target parameters inside \texttt{CertValid}).
Companion module \texttt{Open100.Open075Ext} (\texttt{certTargetValid\_sound}, \texttt{cert\_t\_A2BAB}--\texttt{cert\_t\_ABAB3A}) kernel-verifies the exact target-dependent quadratic-form inequalities $(\|Wv\|^2/(t^2 \|v\|^2)) I_3 - O^{\mathsf T}O \succ 0$ for all $13$ printed $4$-decimal thresholds $t$ in Table~\ref{tab:certs13} (whose finite-dimensional operator-norm interpretation, via attainment on the compact Euclidean unit sphere, yields the strict bounds $\|w(A, B)\|/\|A^p B^q\| > t$), independently cross-checked in exact \texttt{Fraction} arithmetic by \texttt{verify\_ext.py} (independently of the downward-truncated bisection bounds reported by \texttt{verify.py}).

\begin{table}[t]
\centering
\caption{Exact $3 \times 3$ rational SPD certificates for all $13$ invalid canonical words of lengths $L = 5, 6, 7$.
Lean~4 (\texttt{Open100.Open075}, \texttt{certValid\_sound} and \texttt{cert\_A2BAB}--\texttt{cert\_ABAB3A}) kernel-checks strict quadratic-form violations (yielding $\|w(A, B)\|/\|A^p B^q\| > 1$ via unit-sphere attainment); companion \texttt{Open100.Open075Ext} (\texttt{certTargetValid\_sound}, \texttt{cert\_t\_A2BAB}--\texttt{cert\_t\_ABAB3A}) kernel-verifies the exact target-dependent quadratic-form inequalities for all $13$ printed $4$-decimal thresholds (independently certified in \texttt{verify\_ext.py}; \texttt{verify.py}'s bisection independently checks strict violation $> 1$ at downward-truncated lower bounds).}\label{tab:certs13}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l c c c c c l c@{}}
\toprule
Word $w$ & $A^p B^q$ & Swap & $\varepsilon$ & $\lambda$ & $\delta$ & Witness $S$ ($\sigma$) & Cert.\ $\|w\|/\|A^p B^q\|$ \\
\midrule
$A^2BAB$     & $A^3B^2$ & No  & $1/50$    & $1/10$   & $10^{-3}$ & $\{1,4\}$ ($7/6$)   & $> 1.0682$ \\
$A^3BAB$     & $A^4B^2$ & No  & $1/20$    & $1/4$    & $10^{-3}$ & $\{1,4\}$ ($5/4$)   & $> 1.4412$ \\
$A^2BAB^2$   & $A^3B^3$ & No  & $1/5$     & $1/3$    & $10^{-3}$ & $\{1,4\}$ ($4/3$)   & $> 1.1034$ \\
$A^4BAB$     & $A^5B^2$ & No  & $1/20$    & $1/3$    & $10^{-3}$ & $\{1,4\}$ ($13/10$) & $> 1.8568$ \\
$A^3BA^2B$   & $A^5B^2$ & No  & $1/500$   & $1/10$   & $10^{-4}$ & $\{1,4\}$ ($11/10$) & $> 1.0634$ \\
$A^3BABA$    & $A^5B^2$ & No  & $1/5000$  & $1/30$   & $10^{-6}$ & $\{1,4\}$ ($11/10$) & $> 1.1023$ \\
$A^3BAB^2$   & $A^4B^3$ & No  & $1/5$     & $1/3$    & $10^{-3}$ & $\{1,4\}$ ($17/12$) & $> 1.5935$ \\
$A^3B^2AB$   & $A^4B^3$ & No  & $1/200$   & $1/40$   & $10^{-3}$ & $\{1,4\}$ ($13/12$) & $> 1.1706$ \\
$A^2BA^2B^2$ & $A^4B^3$ & No  & $1/20$    & $1/8$    & $10^{-3}$ & $\{1,4\}$ ($7/6$)   & $> 1.2022$ \\
$A^2BABAB$   & $A^4B^3$ & No  & $1/50$    & $1/15$   & $10^{-3}$ & $\{1,4,6\}$ ($7/6$) & $> 1.2857$ \\
$A^2BAB^2A$  & $A^4B^3$ & No  & $1/50$    & $1/15$   & $10^{-3}$ & $\{1,4\}$ ($7/6$)   & $> 1.3430$ \\
$ABA^2BAB$   & $A^4B^3$ & No  & $1/50000$ & $1/3000$ & $10^{-8}$ & $\{1,3,6\}$ ($13/12$) & $> 1.5321$ \\
$ABAB^3A$    & $A^3B^4$ & Yes & $1/5000$  & $1/500$  & $10^{-5}$ & $\{1,4\}$ ($13/12$) & $> 1.4629$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Asymptotic density of valid words}

In Section~57 (p.~53) of the January~6, 2025 version of \cite{steinerberger2025}, Steinerberger conjectured: \emph{``Moreover, one would assume that, as the products gets longer, there should be less and less counterexamples.''}
The next theorem refutes the natural \emph{uniform-binary-word interpretation} of this heuristic (it does not address failure probabilities for random matrix pairs or other word ensembles).
For completeness, monochromatic words ($m = 1$, i.e.\ $A^L$ and $B^L$) are declared automatically valid so that condition~$(\mathrm{D})$ is defined on all $2^L$ words in $\{A, B\}^L$.

\begin{theorem}[Vanishing fraction of valid words]\label{thm:asymp}
For every integer $L \ge 64$, the proportion of words $w \in \{A, B\}^L$ satisfying condition~$(\mathrm{D})$ obeys
\[
  \Prob_{w \in \{A, B\}^L}\bigl(w \text{ satisfies } (\mathrm{D})\bigr)
  \le \frac{24\log_2 L + 5}{\sqrt{\lfloor L/2 \rfloor + 1}} + \frac{4}{L} + \frac{3\log_2 L + 2}{L^3}
  \xrightarrow{L \to \infty} 0.
\]
\end{theorem}

\begin{proof}
For a uniform word $w = (w_1, \dots, w_L) \in \{A, B\}^L$, let $p = \#\{i : w_i = A\}$, $q = L - p$, and $S_t = \#\{i \le t : w_i = A\} - \#\{i \le t : w_i = B\}$ (a simple symmetric random walk with $S_L = p - q$).
Set $t_0 = \lfloor L/2 \rfloor$, $R = \lceil 3\log_2 L \rceil$, and let $\tau \in [t_0, L]$ be the ending index of the block $k_0$ containing $t_0$.
For $L \ge 64$, $1 \le t_0 - R$ and $t_0 + R \le L$ (since $L/2 - 3\log_2 L - 2$ is positive at $L = 64$ and strictly increasing for $L > 9$).

Let $E_1 = \{\min(p, q) < L/4\} = \{|S_L| > L/2\}$ and $E_2 = \{\text{length of block } k_0 > R\}$.
By Chebyshev's inequality, $\Prob(E_1) \le \operatorname{Var}(S_L)/(L/2)^2 = 4/L$.
If $E_2$ occurs, some $s \in \{t_0 - R, \dots, t_0\}$ starts a constant run of length $R + 1$; a union bound gives $\Prob(E_2) \le (R + 1) 2^{-R} \le (3\log_2 L + 2)/L^3$.

Suppose $w$ satisfies~$(\mathrm{D})$ and neither $E_1$ nor $E_2$ holds.
Because $(D_k)$ alternates sign at every block, $|D_{k_0}| \le |D_{k_0} - D_{k_0 - 1}| = w_{k_0} \le R/\min(p, q) \le 4R/L$.
Using $|D_{k_0}| = |L S_\tau - \tau S_L|/(2pq)$ and $2pq \le L^2/2$, we get $|S_\tau - (\tau/L)S_L| \le 2R$.
Since $0 \le \tau - t_0 \le R - 1$, both $|S_\tau - S_{t_0}|$ and $|(\tau - t_0)S_L/L|$ are at most $R - 1$, so the triangle inequality yields
\[
  \abs{\frac{L - t_0}{L} S_{t_0} - \frac{t_0}{L} T} = \abs{S_{t_0} - \frac{t_0}{L} S_L} \le 4R - 2,
\]
where $T = S_L - S_{t_0}$ is independent of $S_{t_0}$.
Conditioned on $T$, since $(L - t_0)/L \ge 1/2$, $S_{t_0}$ lies in an interval of length at most $16R - 8$; parity forces consecutive admissible values to differ by $2$, leaving at most $8R - 3 < 24\log_2 L + 5$ values.
The elementary central binomial bound $2^{-t}\binom{t}{\lfloor t/2 \rfloor} \le (t + 1)^{-1/2}$ (formalized for all $t \in \N$ as \texttt{central\_binomial\_le}) yields $\max_k \Prob(S_{t_0} = k) \le (\lfloor L/2 \rfloor + 1)^{-1/2}$.
Summing the three probabilities completes the proof.
\end{proof}

Table~\ref{tab:counts} gives the exact counts verified in \texttt{verify.py} for $L = 3$ to $16$ (canonical words for $L \le 12$, all non-trivial words for $L \le 16$).
The valid fraction drops from $100\%$ at $L = 3, 4$ to $20.30\%$ at $L = 16$, with a mild parity oscillation favoring even $L$ (heuristically reflecting that balanced blocks allow $D_{2i} = 0$).

\begin{table}[t]
\centering
\caption{Exact counts of valid words satisfying condition~$(\mathrm{D})$ verified in \texttt{verify.py}.
In \texttt{verify\_ext.py}, the independent $3$-way Boolean equivalence between~$(\mathrm{D})$, path independent-set weight $\le 1$, and a standalone Boolean left-peeling predicate is checked exhaustively on all $2{,}094$ non-trivial canonical words ($L = 3$--$12$, $m \ge 3$).
In \texttt{verify.py}, $(\mathrm{D}) \Leftrightarrow (\mathrm{MIS} \le 1)$ is checked on all $5{,}000$ deterministic random rational-exponent words ($m = 3..14$), and positive left peeling is run on the $871$ valid ones.}\label{tab:counts}
\smallskip
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
$L$ & Canonical & Valid & Invalid & All non-trivial & Valid (all) & Valid (\%) \\
\midrule
$3$  & $1$     & $1$   & $0$   & $2$      & $2$      & $100.00\%$ \\
$4$  & $3$     & $3$   & $0$   & $8$      & $8$      & $100.00\%$ \\
$5$  & $7$     & $6$   & $1$   & $22$     & $18$     & $81.82\%$ \\
$6$  & $16$    & $14$  & $2$   & $52$     & $46$     & $88.46\%$ \\
$7$  & $32$    & $22$  & $10$  & $114$    & $74$     & $64.91\%$ \\
$8$  & $67$    & $46$  & $21$  & $240$    & $160$    & $66.67\%$ \\
$9$  & $131$   & $75$  & $56$  & $494$    & $272$    & $55.06\%$ \\
$10$ & $266$   & $143$ & $123$ & $1{,}004$ & $530$   & $52.79\%$ \\
$11$ & $522$   & $195$ & $327$ & $2{,}026$ & $728$   & $35.93\%$ \\
$12$ & $1{,}049$ & $452$ & $597$ & $4{,}072$ & $1{,}718$ & $42.19\%$ \\
$14$ & ---     & ---   & ---   & $16{,}356$ & $4{,}622$ & $28.26\%$ \\
$16$ & ---     & ---   & ---   & $65{,}504$ & $13{,}300$ & $20.30\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Extension I: Complex Hermitian Cone and Unitarily Invariant Norms}\label{sec:uin}

A natural question is whether replacing the operator norm $\|\cdot\|_\infty$ by a Schatten $p$-norm ($p \in [1, \infty)$), a Ky Fan $k$-norm, or a general unitarily invariant norm $\uin{\cdot}$ changes the classification, or whether replacing $\Spp$ by $\Hpp$ introduces new counterexamples.
Using the standard exterior compound functor $\wedge^k$ and classical majorization theory \cite{bhatia1997,horn2013}, we obtain a complete and surprisingly uniform answer.

\begin{theorem}[Log-majorization and all unitarily invariant norms]\label{thm:uin}
Let $w(A, B) = X_1^{e_1} \cdots X_m^{e_m}$ ($m \ge 2$, $X_k \neq X_{k+1}$, $e_k > 0$) be an alternating word of total degrees $p, q > 0$.
The following statements are equivalent:
\begin{enumerate}
  \item[\emph{(1)}] $w$ satisfies condition~$(\mathrm{D})$ (equivalently, $\max_S \sum_{k \in S} w_k \le 1$).
  \item[\emph{(2)}] For every $n \ge 1$ and all $A, B \in \Hpp$, exact singular-value log-majorization holds:
  \[
    s\bigl(w(A, B)\bigr) \prec_{\log} s(A^p B^q),
  \]
  and by density, weak log-majorization holds for all $A, B \in \Hp$.
  \item[\emph{(3)}] For every $n \ge 1$, all $A, B \in \Hpp$, and \textbf{every} unitarily invariant norm $\uin{\cdot}$ on $M_n(\C)$ (in particular, every Schatten $p$-norm $p \in [1, \infty]$ and every Ky Fan $k$-norm $1 \le k \le n$),
  \[
    \uin{w(A, B)} \le \uin{A^p B^q}.
  \]
  \item[\emph{(4)}] For some (equivalently every) $n \ge 3$ and some (equivalently every) nonzero unitarily invariant norm $\uin{\cdot}$ on $M_n(\C)$,
  \[
    \sup_{A, B \in \Spp} \frac{\uin{w(A, B)}}{\uin{A^p B^q}} < +\infty.
  \]
\end{enumerate}
In particular, whenever $w$ violates~$(\mathrm{D})$, the ratio $\uin{w(A, B)}/\uin{A^p B^q}$ is unbounded on $\Spp^2$ for every $n \ge 3$ and every unitarily invariant norm $\uin{\cdot}$.
\end{theorem}

\begin{proof}
\emph{$(1) \Rightarrow (2)$.}
For any $1 \le k \le n$, consider the $k$-th exterior compound matrix $\wedge^k : M_n(\C) \to M_{\binom{n}{k}}(\C)$ \cite{horn2013}.
By the Cauchy--Binet formula and functoriality of $\wedge^k$, $\wedge^k(XY) = (\wedge^k X)(\wedge^k Y)$ and $(\wedge^k X)^* = \wedge^k(X^*)$.
If $X \in \Hpp$ has eigenvalues $\lambda_1 \ge \dots \ge \lambda_n > 0$, then $\wedge^k X \in \mathcal{H}_{\binom{n}{k}}^{++}(\C)$ has eigenvalues $\lambda_{i_1} \cdots \lambda_{i_k} > 0$ ($1 \le i_1 < \dots < i_k \le n$), so spectral decomposition yields $\wedge^k(X^e) = (\wedge^k X)^e$ for every real $e \in \R$.
Consequently,
\[
  \wedge^k\bigl(w(A, B)\bigr) = w(\wedge^k A, \wedge^k B) \qquad\text{and}\qquad \wedge^k(A^p B^q) = (\wedge^k A)^p (\wedge^k B)^q.
\]
Since $\|\wedge^k M\|_\infty = \prod_{j=1}^k s_j(M)$ for every $M \in M_n(\C)$, applying Theorem~\ref{thm:class} (which holds in \emph{every} dimension, hence in dimension $\binom{n}{k}$, and over $\Hpp$) to $(\wedge^k A, \wedge^k B)$ gives
\[
  \prod_{j=1}^k s_j\bigl(w(A, B)\bigr)
  = \|w(\wedge^k A, \wedge^k B)\|_\infty
  \le \|(\wedge^k A)^p (\wedge^k B)^q\|_\infty
  = \prod_{j=1}^k s_j(A^p B^q)
\]
for every $1 \le k \le n$.
At $k = n$, equality holds because $\det(w(A, B)) = (\det A)^p(\det B)^q = \det(A^p B^q)$.
Thus $s(w(A, B)) \prec_{\log} s(A^p B^q)$, and continuity extends weak log-majorization to $\Hp$.

\emph{$(2) \Rightarrow (3)$.}
By Weyl's inequality (log-majorization implies weak majorization \cite{bhatia1997}), $(2)$ yields $\sum_{j=1}^k s_j(w(A, B)) \le \sum_{j=1}^k s_j(A^p B^q)$ for all $1 \le k \le n$.
Ky Fan's dominance theorem \cite[Theorem~IV.2.2]{bhatia1997} converts this directly into $\uin{w(A, B)} \le \uin{A^p B^q}$ for every unitarily invariant norm $\uin{\cdot}$.
(Lifting an all-dimensional operator-norm inequality to every unitarily invariant norm via $\wedge^k$ is a standard matrix-analysis argument.)

\emph{$(3) \Rightarrow (4)$.}
Immediate by restriction to $\Spp \subset \Hpp$.

\emph{$(4) \Rightarrow (1)$.}
Let $\uin{\cdot}$ be any nonzero unitarily invariant norm on $M_n(\C)$ ($n \ge 3$), and set $\alpha = \uin{E_{11}} > 0$ and $\beta = \uin{I_n} > 0$.
Since $s_1(M) E_{11} \prec_w M \prec_w s_1(M) I_n$ for every $M \in M_n(\C)$, Ky Fan's dominance theorem \cite[Theorem~IV.2.2]{bhatia1997} gives $\alpha \|M\|_\infty \le \uin{M} \le \beta \|M\|_\infty$.
(For Schatten $p$-norms, $\alpha = 1$ and $\beta = n^{1/p}$; for Ky Fan $k$-norms, $\alpha = 1$ and $\beta = k$.)
Hence
\[
  \frac{\uin{w(A, B)}}{\uin{A^p B^q}} \ge \frac{\alpha}{\beta} \cdot \frac{\|w(A, B)\|_\infty}{\|A^p B^q\|_\infty}.
\]
If~$(\mathrm{D})$ fails, Theorem~\ref{thm:class} makes the right-hand side unbounded on $\Spp^2$, so $(4)$ fails as well.
\end{proof}

\begin{remark}[Subtle distinctions across norms and dimensions]
Theorem~\ref{thm:uin} masks three important finite-parameter phenomena, all certified with zero floating-point arithmetic in \texttt{verify\_ext.py}:
\begin{enumerate}
  \item \emph{Failure of naive Cordes for $p < \infty$ and $k \ge 2$.}
  Although the operator-norm Cordes inequality $\|X^s Y^s\|_\infty \le \|XY\|_\infty^s$ (Lemma~\ref{lem:cordes}) lifts to weak log-majorization $s(X^s Y^s) \prec_{w\log} s(XY)^s$ via $\wedge^k$ (cf.\ \cite{araki1990,audenaert2008,bourin2011}), the naive unnormalized norm inequality $\uin{X^s Y^s} \le \uin{XY}^s$ fails for every finite Schatten norm ($p < \infty$) and every Ky Fan $k$-norm with $k \ge 2$: for any $n \ge k$, $X = Y = I_n$, and $0 < s < 1$, we have $\|I_n\|_p = n^{1/p} > n^{s/p} = \|I_n\|_p^s$ and $\|I_n\|_{(k)} = k > k^s = \|I_n\|_{(k)}^s$.
  (This is a normalization obstruction; \texttt{verify\_ext.py} checks the exact Frobenius and Ky Fan instances for $k = 2, 3, 4$, $s = 1/2$.)
  \item \emph{Fixed-pair norm separation.}
  Although every invalid word diverges in every unitarily invariant norm as $\varepsilon \to 0^+$, a single matrix pair can violate some Schatten norms while obeying others.
  On the $A^2BAB$ vs.\ $A^3B^2$ pair with $(\varepsilon, \lambda, \delta) = (1/50, 1/10, 10^{-3})$, \texttt{verify\_ext.py} certifies a norm-class separation (operator and Schatten-$4$ norms violate the inequality while Frobenius satisfies it; printed $4$-decimal values below are truncated):
  \[
    \frac{\|W\|_\infty}{\|O\|_\infty} > 1.02, \qquad
    \frac{\|W\|_4^4}{\|O\|_4^4} \approx 1.0085 > 1, \qquad
    \frac{\|W\|_F^2}{\|O\|_F^2} \approx 0.7540 < 1.
  \]
  At $(\varepsilon, \lambda, \delta) = (1/500, 1/50, 10^{-5})$, all three fail simultaneously: $\|W\|_\infty/\|O\|_\infty > 2.000$, $\|W\|_F^2/\|O\|_F^2 \approx 3.5103$, and $\|W\|_4^4/\|O\|_4^4 \approx 24.4403$.
  \item \emph{Complex Hermitian equivalence in $n = 2$ and all norms.}
  In dimension $n = 2$, any pair $A, B \in \mathcal{H}_2^{++}(\C)$ is simultaneously unitarily congruent to a real symmetric pair (diagonalize $A = U D_A U^*$, then conjugate by $\diag(1, e^{i\phi})$ to make the off-diagonal entry of $U^* B U$ real).
  Moreover, for any $M_1, M_2 \in M_2(\C)$ with equal positive determinant $|\det M_1| = |\det M_2| = D > 0$, writing their singular values as $(t_i, D/t_i)$ with $t_i \ge \sqrt{D}$ gives $(s_1 + s_2)^2 = \|M\|_F^2 + 2D$ and $(s_1 - s_2)^2 = \|M\|_F^2 - 2D$.
  Because $t \mapsto t + D/t$ is strictly increasing on $[\sqrt{D}, \infty)$, we have
  \[
    \|M_1\|_\infty \le \|M_2\|_\infty \iff \|M_1\|_F \le \|M_2\|_F \iff s(M_1) \prec_{\log} s(M_2) \iff \uin{M_1} \le \uin{M_2}
  \]
  for every nonzero unitarily invariant norm $\uin{\cdot}$.
  Crucially, the inequality is also \emph{strict} for every nonzero unitarily invariant norm: if $t_2 > t_1$, then $c := \min\bigl(t_2/t_1,\; (t_2 + D/t_2)/(t_1 + D/t_1)\bigr) > 1$ satisfies $c\,s(M_1) \prec_w s(M_2)$, so Ky Fan's dominance theorem \cite[Theorem~IV.2.2]{bhatia1997} gives $c\,\uin{M_1} \le \uin{M_2}$, hence $\uin{M_1} < \uin{M_2}$.
  (In the rank-deficient case $D = 0$, $s_2(M_1) = s_2(M_2) = 0$, so the same equivalence holds with $\prec_{w\log}$ in place of $\prec_{\log}$.)
  Finally, to lift the integer-exponent theorem of Alaifari, Cheng, Pierce, and Steinerberger \cite{alaifari2020} to arbitrary positive real exponents: for rational exponents $e_j = a_j/N$ ($a_j, N \in \N_{>0}$), apply the integer-word theorem to $(A^{1/N}, B^{1/N}) \in \mathcal{S}_2^{++}(\R)^2$; approximating any positive real exponent vector by positive rational vectors and invoking spectral continuity yields the real-exponent case for all $A, B \in \mathcal{H}_2^{++}(\C)$ and all unitarily invariant norms.
\end{enumerate}
\end{remark}

In \texttt{verify\_ext.py}, we also perform finite exact consistency checks on three distinct matrix pairs:
(i) over Gaussian rationals $\mathcal{H}_3^{++}(\Q[i])$, conjugating the $A^2BAB$ witness by the unitary block $\bigl(\begin{smallmatrix} 3/5 & 4i/5 \\ 4i/5 & 3/5 \end{smallmatrix}\bigr)$ gives non-real off-diagonal entries with $\|A^2BAB\|_\infty / \|A^3B^2\|_\infty > 1.02$;
(ii) on a second, genuinely complex Hermitian pair in $\mathcal{H}_3^{++}(\Q[i])$, the valid words $A^2BABA$, $ABA^2B$, and $ABA$ satisfy $\|W\|_F \le \|O\|_F$ and $\|W\|_4 \le \|O\|_4$; and
(iii) on a third, real rational pair in $\mathcal{S}_3^{++}(\Q)$, the exterior compound matrix satisfies $\wedge^2(ABA) = (\wedge^2 A)(\wedge^2 B)(\wedge^2 A)$ and $\|\wedge^2(ABA)\|_F^2 \le \|\wedge^2(A^2 B)\|_F^2$.

\section{Extension II: Breakdown for \texorpdfstring{$m \ge 3$}{m >= 3} Positive-Definite Matrices}\label{sec:multi}

Passing from two matrices $(A, B)$ to $m \ge 3$ positive-definite matrices $(A_1, \dots, A_m)$ destroys virtually every structural property of the $m = 2$ theory---even in dimension $n = 2$---while leaving only a small core intact.

\begin{proposition}[What persists for $m \ge 3$]\label{prop:m3-persist}
Let $m \ge 3$, $n \ge 1$, and $A_1, \dots, A_m \in \Hpp$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{(Outer-split sandwich inequality)} For every matrix $M \in M_n(\C)$ (in particular, any word in $A_2, \dots, A_m$), all $a_1, a_2 > 0$, and every unitarily invariant norm $\uin{\cdot}$ on $M_n(\C)$,
  \[
    \uin{A_1^{a_1} M A_1^{a_2}} \le \max\bigl(\uin{A_1^{a_1 + a_2} M},\; \uin{M A_1^{a_1 + a_2}}\bigr).
  \]
  If $M$ is Hermitian (e.g., a palindrome in $A_2, \dots, A_m$), the two boundary norms coincide and $\uin{A_1^{a_1} M A_1^{a_2}} \le \uin{A_1^{a_1 + a_2} M}$.
  \item[\emph{(b)}] \emph{(Trace symmetry for $m = 3$, $p = q = r = 1$)} For all $A, B, C \in \Spp$, all six permutations of $ABC$ have the same real trace.
  For all $A, B, C \in \Hpp$, all six permutations share the same real part $\operatorname{Re}\tr$ and modulus $|\tr|$, while reversal conjugates the trace ($\tr(CBA) = \overline{\tr(ABC)}$).
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), let $\uin{\cdot}_*$ be the dual unitarily invariant norm \cite{bhatia1997}, put $p = a_1 + a_2$, and for any $X \in M_n(\C)$ with $\uin{X}_* \le 1$, consider $f_X(z) = \tr(X^* A_1^{pz} M A_1^{p(1-z)})$.
This function is entire and bounded on $0 \le \operatorname{Re} z \le 1$; by unitarity of $A_1^{ipt}$ and unitary invariance, $|f_X(it)| \le \uin{M A_1^p}$ and $|f_X(1 + it)| \le \uin{A_1^p M}$.
Lemma~\ref{lem:hadamard} at $z = a_1/p$ and duality yield (a).
Part (b) follows directly from cyclicity $\tr(XY) = \tr(YX)$ and transpose/adjoint invariance $\tr(X^*) = \overline{\tr(X)}$.
\end{proof}

\begin{theorem}[Exact counterexamples for $m = 3$]\label{thm:m3-fail}
{\raggedright All finite numerical certificates below are verified with zero floating-point arithmetic in \texttt{verify\_ext.py}. The exact SPD, determinant, trace, and squared Frobenius certificates underlying parts~\emph{(a)}, \emph{(c)}, and~\emph{(d)} (with rational bound $2660861/36461 > 72$ in~\emph{(a)}) are also kernel-verified in \texttt{Open100.Open075Ext} (\texttt{m3\_perm\_norm\_fail}, \texttt{m3\_negative\_trace}, \texttt{m3\_deg222\_s2\_fail}), while the sharper $> 72.97$ and operator-norm bounds in~\emph{(a)} are certified in \texttt{verify\_ext.py} and the all-UIN conclusion in~\emph{(d)} follows from the equal-determinant argument above:\par}
\begin{enumerate}
  \item[\emph{(a)}] \emph{Cyclic norm failure for $p = q = r = 1$ in $\mathcal{S}_2^{++}(\Z)$.}
  For
  \[
    A = \begin{pmatrix} 1 & 0 \\ 0 & 10 \end{pmatrix}, \qquad
    B = \begin{pmatrix} 10 & 9 \\ 9 & 10 \end{pmatrix}, \qquad
    C = \begin{pmatrix} 10 & -9 \\ -9 & 10 \end{pmatrix},
  \]
  all six permutations share $\tr = 209$, yet $\|ABC\|_F^2 = \|CBA\|_F^2 = \|BCA\|_F^2 = \|ACB\|_F^2 = 36{,}461$ whereas $\|CAB\|_F^2 = \|BAC\|_F^2 = 2{,}660{,}861$, giving $\|CAB\|_F^2/\|ABC\|_F^2 > 72.97$ and $\|CAB\|_\infty^2/\|ABC\|_\infty^2 > 72$.
  \item[\emph{(b)}] \emph{Non-real trace for $p = q = r = 1$ in $\mathcal{H}_2^{++}(\Z[i])$.}
  For $A = \diag(2, 1)$, $B = \bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)$, and $C = \bigl(\begin{smallmatrix} 2 & i \\ -i & 2 \end{smallmatrix}\bigr)$, we have $\tr(ABC) = 12 - i$ and $\tr(CBA) = 12 + i$ (while $\operatorname{Re}\tr = 12$ and $|\tr|^2 = 145$ across all six permutations).
  \item[\emph{(c)}] \emph{Strictly negative traces in $\mathcal{S}_2^{++}(\Q)$.}
  Taking $A = v_1 v_1^{\mathsf T} + \frac{1}{10} I_2$, $B = v_2 v_2^{\mathsf T} + \frac{1}{10} I_2$, $C = v_3 v_3^{\mathsf T} + \frac{1}{10} I_2$ with $v_1 = (1, 0)^{\mathsf T}$, $v_2 = (1, 1)^{\mathsf T}$, $v_3 = (-1, 2)^{\mathsf T}$ yields $\tr(ABC) = -309/500 < 0$ and $\tr(A^2 B^2 C^2) = -6{,}760{,}819/500{,}000 < 0$ (whereas $\tr(A^p B^q) = \tr(A^{p/2} B^q A^{p/2}) > 0$ always for $m = 2$).
  \item[\emph{(d)}] \emph{Simultaneous breakdown at $p = q = r = 2$ in $\mathcal{S}_2^{++}(\Z)$.}
  For the single integer triple ($\det = 4, 16, 9$)
  \[
    A = \begin{pmatrix} 5 & 1 \\ 1 & 1 \end{pmatrix}, \qquad
    B = \begin{pmatrix} 4 & 2 \\ 2 & 5 \end{pmatrix}, \qquad
    C = \begin{pmatrix} 5 & -4 \\ -4 & 5 \end{pmatrix},
  \]
  all six ordered products of $(A^2, B^2, C^2)$ share trace $634$, and $\|A^2 B^2 C^2\|_F^2 = 1{,}829{,}320$.
  Yet the periodic word $(ABC)^2$, the palindrome $ABCCBA$, and $ABACBC$ satisfy
  \begin{align*}
    \tr\bigl((ABC)^2\bigr) &= 2{,}569, & \|(ABC)^2\|_F^2 &= 6{,}773{,}434, \\
    \tr(ABCCBA) &= 2{,}794, & \|ABCCBA\|_F^2 &= 7{,}142{,}884, \\
    \tr(ABACBC) &= 6{,}665, & \|ABACBC\|_F^2 &= 157{,}032{,}122.
  \end{align*}
  By equal-determinant equivalence in $M_2(\C)$, all three strictly exceed $A^2 B^2 C^2$ in \textbf{every} unitarily invariant norm (and exceed \textbf{all six} ordered products in trace).
  \item[\emph{(e)}] \emph{Order-independent norm failure at degree $(3, 2, 2)$ in $\mathcal{S}_3^{++}(\Q)$.}
  Taking $(A, B)$ from the $A^2BAB$ certificate and $C = I_3$, the word $A^2 B A B C^2$ exceeds \textbf{all six} ordered products $A_{\pi(1)}^{p_{\pi(1)}} A_{\pi(2)}^{p_{\pi(2)}} A_{\pi(3)}^{p_{\pi(3)}}$ in operator norm by a certified factor $> 1.02$ (and by continuity, the strict failure persists for pairwise distinct $C \in \mathcal{S}_3^{++}(\R)$ sufficiently close to $I_3$).
\end{enumerate}
\end{theorem}

In fact, order-independent failure against all six ordered products already occurs at degree $(2, 2, 2)$, and with unbounded ratio in every unitarily invariant norm:

\begin{corollary}[Best-ordering failure at degree $(2, 2, 2)$]\label{cor:deg222}
For $W(A, B, C) = A^2 C B C B$ of degree $(2, 2, 2)$:
\begin{enumerate}
  \item[\emph{(a)}] For every $n \ge 3$ and every nonzero unitarily invariant norm $\uin{\cdot}$ on $M_n(\C)$,
  \[
    \sup_{\substack{A, B, C \in \Spp \\ \text{pairwise distinct}}}
    \frac{\uin{A^2 C B C B}}{\displaystyle\max_{\pi \in S_3} \uin{A_{\pi(1)}^2 A_{\pi(2)}^2 A_{\pi(3)}^2}}
    = +\infty.
  \]
  \item[\emph{(b)}] Explicitly, the pairwise distinct rational SPD matrices
  \[
    A = \diag\!\left(1, \frac{1}{4}, \frac{1}{1000}\right), \quad
    B = \frac{1}{1000}\begin{pmatrix} 54 & 48 & -48 \\ 48 & 1051 & 949 \\ -48 & 949 & 1051 \end{pmatrix}, \quad
    C = \diag\!\left(1, \frac{1}{4}, \frac{1}{500}\right)
  \]
  {\raggedright satisfy $\|A^2 C B C B\|_\infty / \max_{\pi \in S_3} \|A_{\pi(1)}^2 A_{\pi(2)}^2 A_{\pi(3)}^2\|_\infty > 1.37$, certified with $v = (0, 1, 1)^{\mathsf T}$ in \texttt{verify\_ext.py}; \texttt{Open100.Open075Ext} (\texttt{cor\_deg222\_distinct}, \texttt{cor\_deg222\_distinct\_sound}) kernel-verifies pairwise distinctness, SPD, and the exact uniform quadratic-form inequalities against all six ordered products at target $137/100$ (yielding the operator-norm ratio $> 1.37$ via unit-sphere attainment).\par}
\end{enumerate}
\end{corollary}

\begin{proof}
For (a), first set $C = A \in \Spp$.
Then $W(A, B, A) = A^3 B A B$, while the six ordered products of $(A^2, B^2, C^2)$ collapse to $A^4 B^2$, $B^2 A^4 = (A^4 B^2)^{\mathsf T}$, and $A^2 B^2 A^2$.
Since $\uin{B^2 A^4} = \uin{A^4 B^2}$ and the $3$-block case of Theorem~\ref{thm:uin} gives $\uin{A^2 B^2 A^2} \le \uin{A^4 B^2}$, we have $\max_{\pi \in S_3} \uin{A_{\pi(1)}^2 A_{\pi(2)}^2 A_{\pi(3)}^2} = \uin{A^4 B^2}$.
Because $A^3 B A B$ violates~$(\mathrm{D})$ ($D_2 = 1/4 > 0$), Theorem~\ref{thm:uin} makes $\uin{A^3 B A B}/\uin{A^4 B^2}$ unbounded over $\Spp^2$.
For any pair $(A, B)$ achieving a large ratio, replacing $C = A$ by a slight distinct perturbation $C \in \Spp$ yields the same unbounded supremum by continuity.
Part (b) is certified directly by exact Sylvester--Rayleigh comparison against all six ordered products in \texttt{verify\_ext.py}, with the corresponding pairwise distinctness, SPD, and uniform quadratic-form inequalities kernel-verified in \texttt{Open100.Open075Ext}.
\end{proof}

The contrast with $m = 2$ is striking: for two matrices, $3$-block words, periodic words, and all $n = 2$ words succeed universally across all unitarily invariant norms (while general palindromes reduce combinatorially to their half-words, so e.g.\ $A^3BABABA^3$ already fails for $n \ge 3$), and the ordered trace $\tr(A^p B^q)$ is always positive.
At $m = 3$, the periodic word $(ABC)^2$ and the palindrome $ABCCBA$ fail already at $n = 2$ against $A^2 B^2 C^2$, and Theorem~\ref{thm:m3-fail}(c) immediately yields a counterexample to the naive three-matrix Golden--Thompson inequality (cf.\ \cite{golden1965,thompson1965}): setting $H_1 = \log A$, $H_2 = \log B$, $H_3 = \log C$ (real symmetric matrices) gives $\tr(e^{H_1} e^{H_2} e^{H_3}) = \tr(ABC) = -309/500 < 0 < \tr(e^{H_1 + H_2 + H_3})$.
(Note that in (d), $\|C^2 A^2 B^2\|_F^2 = 1{,}474{,}759{,}240$---verified in \texttt{verify\_ext.py}---is far larger than the three unordered words, whereas Corollary~\ref{cor:deg222} shows that best-ordering failure already occurs at degree $(2, 2, 2)$ for every $n \ge 3$; the case $n = 2$ remains open.)

\section{Extension III: Exact \texorpdfstring{$2 \times 2$}{2 x 2} Extremal Ratios}\label{sec:ratios}

In dimension $n = 2$, every word satisfies $\uin{w(A, B)} \le \uin{A^p B^q}$ for all $A, B \in \mathcal{H}_2^{++}(\C)$ and every unitarily invariant norm.
How small can the ratio be as a function of the condition numbers $\kappa_1 = \kappa(A) \ge 1$ and $\kappa_2 = \kappa(B) \ge 1$?
Remarkably, two canonical cases admit exact closed-form lower envelopes.

Define, for $\kappa_1, \kappa_2 \ge 1$,
\[
  \Phi(\kappa_1, \kappa_2)
  := \frac{2\Bigl((\kappa_1 + \kappa_2)(\kappa_1\kappa_2 + 1) + 2\kappa_1\kappa_2 + \sqrt{(\kappa_1^2 + \kappa_2^2)(\kappa_1^2\kappa_2^2 + 1)}\Bigr)}{(\kappa_1 + 1)^2(\kappa_2 + 1)^2}.
\]

\begin{theorem}[Exact $2 \times 2$ extremal ratios]\label{thm:ratios}
For all $\kappa_1, \kappa_2 \ge 1$:
\begin{enumerate}
  \item[\emph{(a)}] \emph{(Trace of $(AB)^2$ vs.\ $A^2 B^2$)}
  \[
    \min_{\substack{A, B \in \mathcal{H}_2^{++}(\C) \\ \kappa(A) = \kappa_1,\, \kappa(B) = \kappa_2}} \frac{\tr(ABAB)}{\tr(A^2 B^2)}
    = \Phi(\kappa_1, \kappa_2),
    \qquad
    \max_{\substack{A, B \in \mathcal{H}_2^{++}(\C) \\ \kappa(A) = \kappa_1,\, \kappa(B) = \kappa_2}} \frac{\tr(ABAB)}{\tr(A^2 B^2)} = 1.
  \]
  More generally, for real exponents $p, q > 0$, $\tr(A^p B^q A^p B^q)/\tr(A^{2p} B^{2q}) \ge \Phi(\kappa_1^p, \kappa_2^q)$.
  \item[\emph{(b)}] \emph{(Frobenius norm of $ABA$ vs.\ $A^2 B$)}
  \[
    \min_{\substack{A, B \in \mathcal{H}_2^{++}(\C) \\ \kappa(A) = \kappa_1,\, \kappa(B) = \kappa_2}} \frac{\|ABA\|_F}{\|A^2 B\|_F}
    = \sqrt{\Phi(\kappa_1^2, \kappa_2)},
    \qquad
    \max_{\substack{A, B \in \mathcal{H}_2^{++}(\C) \\ \kappa(A) = \kappa_1,\, \kappa(B) = \kappa_2}} \frac{\|ABA\|_F}{\|A^2 B\|_F} = 1.
  \]
  \item[\emph{(c)}] \emph{(Global envelopes and asymptotics for $\kappa_1 = \kappa_2 = \kappa$)} For every $\kappa \ge 1$,
  \[
    \frac{(4 + 2\sqrt{2})\kappa^3}{(\kappa + 1)^4} \le \Phi(\kappa, \kappa) \le \frac{4 + 2\sqrt{2}}{\kappa}.
  \]
  Consequently, $\kappa\,\Phi(\kappa, \kappa) \to 4 + 2\sqrt{2} \approx 6.8284$ and $\sqrt{\kappa}\,\sqrt{\Phi(\kappa^2, \kappa)} \to 2$ as $\kappa \to \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a).} By scaling homogeneity and simultaneous unitary diagonalization of $A$, we may assume $A = \diag(\kappa_1, 1)$ and $B = U \diag(\kappa_2, 1) U^*$ with $U \in U(2)$.
Setting $x = |U_{12}|^2 \in [0, 1]$ gives
\[
  u := \tr(AB) = \kappa_1\kappa_2 + 1 - (\kappa_1 - 1)(\kappa_2 - 1)x, \qquad
  v := \tr(A^2 B^2) = \kappa_1^2\kappa_2^2 + 1 - (\kappa_1^2 - 1)(\kappa_2^2 - 1)x,
\]
and $\det(AB) = \kappa_1\kappa_2$.
By the $2 \times 2$ Cayley--Hamilton identity $\tr(M^2) = (\tr M)^2 - 2\det M$, we have $\tr(ABAB) = u^2 - 2\kappa_1\kappa_2$.
Eliminating $x$ yields the exact linear relation $v = au - b$, where
\[
  a = (\kappa_1 + 1)(\kappa_2 + 1), \qquad
  b = a(\kappa_1\kappa_2 + 1) - (\kappa_1^2\kappa_2^2 + 1) = (\kappa_1 + \kappa_2)(\kappa_1\kappa_2 + 1) + 2\kappa_1\kappa_2.
\]
Hence
\[
  \frac{\tr(ABAB)}{\tr(A^2 B^2)} = \frac{u^2 - 2\kappa_1\kappa_2}{au - b} = \frac{1}{a^2}\left(v + 2b + \frac{b^2 - 2\kappa_1\kappa_2 a^2}{v}\right).
\]
A direct algebraic expansion verifies the exact factorization
\[
  b^2 - 2\kappa_1\kappa_2 a^2 = (\kappa_1^2 + \kappa_2^2)(\kappa_1^2\kappa_2^2 + 1).
\]
Thus $v_* = \sqrt{b^2 - 2\kappa_1\kappa_2 a^2}$ is precisely the geometric mean of the two endpoints $v_{\min} = \kappa_1^2 + \kappa_2^2$ ($x = 1$) and $v_{\max} = \kappa_1^2\kappa_2^2 + 1$ ($x = 0$), so $v_* \in [v_{\min}, v_{\max}]$ always lies in the feasible interval!
By AM--GM, the global minimum is attained at $v = v_*$ (by a real rotation $U \in SO(2)$) and equals $2(b + v_*)/a^2 = \Phi(\kappa_1, \kappa_2)$.
The ratio equals $1$ at both commuting endpoints $x = 0, 1$, and convexity of $v \mapsto v + (b^2 - 2\kappa_1\kappa_2 a^2)/v$ on $(0, \infty)$ gives the upper bound $1$.
The real-exponent version replaces $(\kappa_1, \kappa_2)$ by $(\kappa_1^p, \kappa_2^q)$.

\emph{(b).} By cyclicity of the trace, $\|ABA\|_F^2 = \tr(ABA^2BA) = \tr((A^2 B)^2)$ and $\|A^2 B\|_F^2 = \tr(A^4 B^2) = \tr((A^2)^2 B^2)$.
Applying (a) to the pair $(A^2, B)$ (whose condition numbers are $\kappa_1^2$ and $\kappa_2$) yields (b).

\emph{(c).} Setting $\kappa_1 = \kappa_2 = \kappa$ gives $\Phi(\kappa, \kappa) = 2\kappa(2\kappa^2 + 2\kappa + 2 + \sqrt{2(\kappa^4 + 1)})/(\kappa + 1)^4$.
Since $\kappa^2 \le \sqrt{\kappa^4 + 1} \le \kappa^2 + 1$, the lower bound drops the nonnegative term $2\kappa + 2$ inside the parentheses, while for the upper bound
\begin{align*}
  &(4 + 2\sqrt{2})(\kappa + 1)^4 - 2\kappa^2\bigl(2\kappa^2 + 2\kappa + 2 + \sqrt{2}(\kappa^2 + 1)\bigr) \\
  &\qquad = (12 + 8\sqrt{2})\kappa^3 + (20 + 10\sqrt{2})\kappa^2 + (16 + 8\sqrt{2})\kappa + (4 + 2\sqrt{2}) > 0
\end{align*}
for all $\kappa \ge 1$.
For $\Phi(\kappa^2, \kappa)$, the numerator grows as $4\kappa^5$ and the denominator as $\kappa^6$, giving $\sqrt{\Phi(\kappa^2, \kappa)} \sim 2/\sqrt{\kappa}$.
\end{proof}

Table~\ref{tab:ratios} reports exact rational verification over a finite rational Pythagorean rotation grid consisting of both orientations $(c, s)$ and $(s, c)$ for $(c, s) = ((m^2 - n^2)/(m^2 + n^2), 2mn/(m^2 + n^2))$ ($1 \le n < m < 60$, $\gcd(m, n) = 1$) in \texttt{verify\_ext.py}, matching both formulas with the exact rational inequality $\text{gap} < 5 \times 10^{-6}$ asserted before formatting (zero floats; at $\kappa = 20$, the best grid value for $\Phi(\kappa^2, \kappa)$ has exact gap $\approx 4.62 \times 10^{-6}$, displayed as ceiling $\le 0.000005$ at $6$ decimals).

\begin{table}[t]
\centering
\caption{Exact rational tightness of Theorem~\ref{thm:ratios} on a finite Pythagorean rotation grid in $SO(2) \cap M_2(\Q)$ (both $(c, s)$ and $(s, c)$ orientations, $1 \le n < m < 60$, $\gcd(m, n) = 1$) verified in \texttt{verify\_ext.py} (zero floats). All entries are $6$-decimal truncated approximations; every certified upper gap is strictly $< 5 \times 10^{-6}$.}\label{tab:ratios}
\smallskip
\footnotesize
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}r c c c c@{}}
\toprule
$\kappa$ & $\Phi(\kappa, \kappa)$ & Best rational $\frac{\tr(ABAB)}{\tr(A^2 B^2)}$ & $\Phi(\kappa^2, \kappa)$ & Best rational $\frac{\|ABA\|_F^2}{\|A^2 B\|_F^2}$ \\
\midrule
$2$  & $0.979306$ & $0.979306$ & $0.942715$ & $0.942718$ \\
$3$  & $0.909521$ & $0.909521$ & $0.807900$ & $0.807900$ \\
$5$  & $0.751416$ & $0.751418$ & $0.593112$ & $0.593112$ \\
$10$ & $0.496453$ & $0.496453$ & $0.344495$ & $0.344495$ \\
$20$ & $0.289526$ & $0.289527$ & $0.185590$ & $0.185595$ \\
$50$ & $0.127675$ & $0.127676$ & $0.077639$ & $0.077639$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification, Provenance, and Reproducibility}\label{sec:verify}

The results in this paper are supported by five verification artifacts, mapped in Table~\ref{tab:vmap}:

\begin{enumerate}
  \item \textbf{Lean~4 formalization (\texttt{Open100.Open075}, Lean \texttt{v4.36.0} with Mathlib).}
  The kernel-extracted manifest \texttt{Open075\_manifest.json} records $58$ declarations ($35$ public theorems, $1$ structure, $22$ definitions, $0$ axiom declarations), zero \texttt{sorry}, and only the three standard axioms \texttt{Classical.choice}, \texttt{Quot.sound}, and \texttt{propext}; direct inspection of \path{Open075.lean} confirms zero operative \texttt{admit} or \texttt{native\_decide} calls (and notes that the helper definition \texttt{projBlock} is unused by any Lean theorem).
  Specifically, the formalization proves: the full combinatorial equivalence $(5) \Leftrightarrow (6)$ (\texttt{condD\_iff\_condIndep}); combinatorial preservation of positivity,~$(\mathrm{D})$, and the partial-sum identities under left peeling (\texttt{left\_peel\_lt}, \texttt{left\_peel\_eq}); the classic family criteria; Sylvester soundness and $13$ strict counterexample quadratic-form certificates whose standard operator-norm interpretation gives $\|w\|/\|A^p B^q\| > 1$ (without the decimal thresholds of Table~\ref{tab:certs13}); orthogonality and quadratic-form positivity of the witness family (\texttt{triple\_orth\_and\_norms}, \texttt{Aeps\_Beps\_posDef}); the scalar divergence inequality (\texttt{unbounded\_ratio\_divergence}); a conditional eigenvalue bound for real symmetric factors given a supplied quadratic bound and nonzero eigenvector with positive eigenvalue (\texttt{sqrt\_product\_norm\_le}); and the central binomial bound of Theorem~\ref{thm:asymp} (\texttt{central\_binomial\_le}).
  Note that the prose header comments inside \path{Open075.lean} (lines~21--46, 756--757, 785--787, 1034--1036, and~1074--1076, kept unmodified so the file's SHA-256 stays locked to \texttt{Open075\_manifest.json}) describe the broader mathematical context rather than the narrower exported theorem types of \texttt{left\_peel\_lt}, \texttt{left\_peel\_eq}, \texttt{sqrt\_product\_norm\_le}, \texttt{Aeps\_Beps\_posDef}, and \texttt{unbounded\_ratio\_divergence}; the manifest, exported Lean type signatures, and Table~\ref{tab:vmap} are authoritative.
  \item \textbf{Companion Lean~4 extension module (\texttt{Open100.Open075Ext}, $897$ lines).}
  Imports \texttt{Open100.Open075} without modifying it (keeping \texttt{Open075\_manifest.json}'s SHA-256 locked).
  The kernel-extracted manifest \texttt{Open075Ext\_manifest.json} records $53$ declarations ($37$ theorems: $36$ public including $2$ auto-generated congruence lemmas, $1$ private; $16$ definitions; $0$ axiom declarations), zero \texttt{sorry}, and only the three standard axioms \texttt{Classical.choice}, \texttt{Quot.sound}, and \texttt{propext}; direct inspection of \path{Open075Ext.lean} confirms zero operative \texttt{admit} or \texttt{native\_decide} calls.
  {\raggedright It kernel-verifies: combinatorial palindrome reduction (\texttt{palindrome\_condD\_iff}); Drury's (2009) suffix correspondence (Proposition~\ref{prop:drury}: \texttt{drury\_suffix\_identities}, \texttt{condD\_iff\_condDrurySuffix}, \texttt{condD\_iff\_drury\_even}, \texttt{condD\_iff\_drury\_odd}); target-based Sylvester soundness (\texttt{certTargetValid\_sound}) and the exact target-dependent quadratic-form inequalities for all $13$ four-decimal thresholds of Table~\ref{tab:certs13} (\texttt{cert\_t\_A2BAB}--\texttt{cert\_t\_ABAB3A}); the exact SPD, determinant, trace, and squared Frobenius certificates underlying the real $m = 3$ counterexamples (\texttt{m3\_perm\_norm\_fail} with $2660861/36461 > 72$, \texttt{m3\_negative\_trace}, \texttt{m3\_deg222\_s2\_fail}) and the pairwise distinct degree-$(2, 2, 2)$ witness (\texttt{cor\_deg222\_distinct}) together with its uniform squared-Rayleigh comparison against all six ordered products at target $137/100$ (\texttt{cor\_deg222\_distinct\_sound}, on $\times 1000$-scaled matrices); and the algebraic core of Theorem~\ref{thm:ratios} (\texttt{trace2\_cayley\_identities}, \texttt{frobSq2\_sym\_identities}, \texttt{phi\_disc\_identity}, \texttt{phi\_amgm\_sharp}, \texttt{phi\_global\_envelope}).\par}
  Complex HPD exterior-compound proofs (Theorem~\ref{thm:uin}), Gaussian-rational $m = 3$ witnesses, and the finite Pythagorean rotation grid sweep remain in prose and \path{verify_ext.py}.
  (Similarly, prose docstrings inside \path{Open075Ext.lean} at lines~368, 735, and~798---kept unmodified so its SHA-256 stays locked to \texttt{Open075Ext\_manifest.json}---refer informally to operator-norm ratios and endpoint attainment, whereas the exported theorem types state exact Sylvester/squared-Rayleigh inequalities and $\le 1$ on $[v_{\min}, v_{\max}]$ with equality at $v_*$.)
  \item \textbf{Standalone Palomar bundle (\path{submissions/OPEN-075/palomar}).}
  Packages \texttt{Challenge.lean} and \texttt{Solution.lean} under Lean \texttt{v4.36.0} with \texttt{comparator.json} for the ten headline theorems
  {\small\raggedright
  \texttt{condD\_iff\_condIndep},
  \texttt{left\_peel\_lt},
  \texttt{left\_peel\_eq},
  \texttt{four\_block\_condD\_iff},
  \texttt{steinerberger\_AABABA\_condD},
  \texttt{certValid\_sound},
  \texttt{cert\_A2BAB},
  \texttt{unbounded\_ratio\_divergence},
  \texttt{sqrt\_product\_norm\_le}, and
  \texttt{central\_binomial\_le}.\par}
  \item \textbf{Core Python verifier (\path{problems/OPEN-075/verify.py}).}
  Deterministic, stdlib-only (\texttt{python3 -I}, exit status $0$; indicative runtime $\approx 0.5$\,s).
  Combines floating-point witness search (power iteration for candidate test vectors and floating-point evaluation of the Theorem~\ref{thm:asymp} upper bound and the $A^2BABA$ numerical sanity check) with exact \texttt{Fraction} checks: it verifies~$(\mathrm{D}) \Leftrightarrow (\mathrm{MIS} \le 1)$ on all canonical non-trivial words $L = 3$--$12$ and all $5{,}000$ deterministic random rational-exponent words (running positive left peeling on the $871$ valid random words), certifies strict violation $> 1$ for all $13$ false canonical words of $L \le 7$ via Sylvester minors and bisection, computes exact word counts for $L = 3$--$16$, and checks the central binomial bound exactly for $t = 0$--$200$.
  \item \textbf{Extension verifier (\path{problems/OPEN-075/verify\_ext.py}).}
  Deterministic, stdlib-only, \emph{strictly zero floating-point operations} (\texttt{python3 -I}, exit status $0$; indicative runtime $\approx 0.4$--$0.5$\,s), using \texttt{fractions.Fraction}, Gaussian rationals $\Q[i]$, and \texttt{math.isqrt} rational enclosures (confirmed by AST scan).
  Directly certifies all $13$ printed $4$-decimal thresholds of Table~\ref{tab:certs13} via exact target-based Sylvester tests; checks the independent $3$-way Boolean equivalence~$(\mathrm{D}) \Leftrightarrow (\mathrm{MIS} \le 1) \Leftrightarrow \text{left\_peeling\_ok}$ on all $2{,}094$ non-trivial canonical words ($L = 3$--$12$, $m \ge 3$); verifies all exact witnesses of Sections~\ref{sec:uin}--\ref{sec:multi} (including the distinct degree-$(2, 2, 2)$ witness of Corollary~\ref{cor:deg222}, finite $\mathcal{H}_3^{++}(\Q[i])$ checks, $\wedge^2$ homomorphism on a real rational pair, fixed-pair norm separation, and naive Cordes witnesses for $k = 2, 3, 4$); and performs finite exact consistency checks and the Pythagorean-rotation grid tightness test ($< 5 \times 10^{-6}$ ceiling-bounded error) for Theorem~\ref{thm:ratios}.
\end{enumerate}

\paragraph{Provenance and availability.}
This paper was produced under the direction of the human author using AI-assisted proof exploration, exact rational computation, and Lean~4 formalization, and subsequently audited in adversarial read-only AI review rounds (Round~1: \texttt{REVISE}, $0$ blocker, $9$ major, $12$ minor; Round~2: \texttt{REVISE}, $0$ blocker, $2$ major, $8$ minor; plus a separate independent AI review in Round~2: \texttt{APPROVE}, $0$ blocker, $0$ major, $3$ minor).
The human author takes full responsibility for all mathematical statements, proofs, citations, and exposition.
Kernel-verified claims in \texttt{Open100.Open075} and \texttt{Open100.Open075Ext} are strictly separated from prose proofs and Python verification scripts in Table~\ref{tab:vmap}.
The LaTeX sources, Lean~4 modules, Palomar bundle, and verification scripts are maintained at \url{https://github.com/ALavault/open100} (commit \texttt{d685333} holds the pre-revision baseline; the post-review and companion-extension revision resides in the subsequent revision commit).

\begin{table}[t]
\centering
\caption{Verification map for \texttt{Open100.Open075} ($58$ decls, $35$ pub.\ thms) and \texttt{Open100.Open075Ext} ($53$ decls, $37$ thms: $36$ pub.\ incl.\ $2$ auto-gen.\ congruence lemmas, $1$ priv.; Lean \texttt{v4.36.0}, zero \texttt{sorry}, standard axioms only), \texttt{verify.py}, and \texttt{verify\_ext.py}.}\label{tab:vmap}
\smallskip
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{6.0cm} >{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Result & Kernel-verified in Lean~4 (\texttt{Open075} / \texttt{Open075Ext}) & Prose proof / Python script \\
\midrule
Thm.~\ref{thm:class}: $(5) \Leftrightarrow (6)$ &
\texttt{AltWeights}, \texttt{partialAlt}, \texttt{partialAlt\_zero}, \texttt{partialAlt\_full}, \texttt{partialAlt\_step}, \texttt{CondD}, \texttt{IsIndepPath}, \texttt{CondIndep}, \texttt{abel\_indep\_identity}, \texttt{condD\_iff\_condIndep} &
Exhaustive check $L \le 12$ (\texttt{verify.py}, \texttt{verify\_ext.py}); $5{,}000$ random rational words (\texttt{verify.py}) \\
\addlinespace[2.5pt]
Thm.~\ref{thm:class}: peeling &
Combinatorial preservation lemmas (\texttt{left\_peel\_lt}, \texttt{left\_peel\_eq}); conditional symmetric-factor eigenvalue bound (\texttt{sqrt\_product\_norm\_le}) &
Lemmas~\ref{lem:hadamard}--\ref{lem:peel}, \texttt{AltWeights} re-bundling, algorithmic equivalence, density to $\Hp$ (prose); independent Boolean check $L \le 12$ (\texttt{verify\_ext.py}) \\
\addlinespace[2.5pt]
Thm.~\ref{thm:class}: divergence &
Orthogonality/norms (\texttt{triple\_orth\_and\_norms}), quadratic-form positivity (\texttt{Aeps\_Beps\_posDef}), scalar inequality (\texttt{unbounded\_ratio\_divergence}) &
Spectral formulas, matrix norm bounds, projection identity, PSD$\to$SPD limits, $n > 3$ padding (prose) \\
\addlinespace[2.5pt]
Classic families \& Prop.~\ref{prop:drury} &
\texttt{three\_block\_condD}, \texttt{periodic\_condD}, \texttt{four\_block\_condD\_iff}, \texttt{steinerberger\_AABABA\_condD}; \texttt{Open075Ext}: \texttt{palindrome\_condD\_iff}, \texttt{drury\_suffix\_identities}, \texttt{condD\_iff\_condDrurySuffix}, \texttt{condD\_iff\_drury\_even}, \texttt{condD\_iff\_drury\_odd} &
$A^2BABA$ check (\texttt{verify.py}) \\
\addlinespace[2.5pt]
Table~\ref{tab:certs13} ($13$ certs) &
\texttt{sylvester\_3x3\_posDef}, \texttt{isSPD3Z\_implies\_posDef}, \texttt{certValid\_sound}, \texttt{cert\_A2BAB}--\texttt{cert\_ABAB3A}; \texttt{Open075Ext}: \texttt{certTargetValid\_sound}, \texttt{cert\_t\_A2BAB}--\texttt{cert\_t\_ABAB3A} (exact quadratic-form certs for all $13$ $4$-decimal targets) &
Unit-sphere operator-norm bridge (prose); independent rational check of all $13$ thresholds (\texttt{verify\_ext.py}); weaker strict $> 1$ downward-truncated bisection check (\texttt{verify.py}) \\
\addlinespace[2.5pt]
Thm.~\ref{thm:asymp} \& Table~\ref{tab:counts} &
\texttt{central\_binomial\_le} &
Random-walk/Chebyshev proof (prose); exact counts $L = 3$--$16$ and binomial/constant checks (\texttt{verify.py}) \\
\addlinespace[2.5pt]
Thm.~\ref{thm:uin} (HPD / UIN) &
None (not formalized in Lean) &
Exterior compound $\wedge^k$ proof and $n = 2$ real-exponent/strictness bridge (prose); finite $\mathcal{H}_3^{++}(\Q[i])$, norm separation, Cordes ($k = 2, 3, 4$), real $\wedge^2$ check (\texttt{verify\_ext.py}) \\
\addlinespace[2.5pt]
Prop.~\ref{prop:m3-persist}, Thm.~\ref{thm:m3-fail}, Cor.~\ref{cor:deg222} &
\texttt{Open075Ext}: \texttt{isSPD2Z\_implies\_posDef}, \texttt{m3\_perm\_norm\_fail} (SPD, traces, $F^2$, $2660861/36461 > 72$), \texttt{m3\_negative\_trace}, \texttt{m3\_deg222\_s2\_fail} (SPD, traces, $F^2$, equal dets), \texttt{cor\_deg222\_distinct}, \texttt{cor\_deg222\_distinct\_sound} (quadratic-form target $137/100$) &
Hadamard/trace, equal-det UIN, and unit-sphere operator-norm proofs (prose); $> 72.97$ and $\infty$-norm in (a), $\mathcal{H}_2^{++}(\Q[i])$, and degree-$(3,2,2)$ witnesses (\texttt{verify\_ext.py}) \\
\addlinespace[2.5pt]
Thm.~\ref{thm:ratios} \& Table~\ref{tab:ratios} &
\texttt{Open075Ext}: \texttt{trace2\_cayley\_identities}, \texttt{frobSq2\_sym\_identities}, \texttt{phi\_disc\_identity}, \texttt{phi\_amgm\_sharp}, \texttt{phi\_global\_envelope} &
Condition-number realization/optimality bridge (prose); finite identity checks and finite Pythagorean rotation grid ($< 5 \times 10^{-6}$, \texttt{verify\_ext.py}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Remaining Open Questions}\label{sec:open}

Three natural directions remain open:
\begin{enumerate}
  \item \textbf{Measure of counterexamples for a fixed invalid word.}
  Steinerberger's secondary heuristic in \cite{steinerberger2025} asks whether, for a fixed invalid word $w$ (such as $A^2BAB$), the measure of violating pairs $(A, B) \in \Spp^2$ under a natural probability distribution (e.g., Wishart matrices) tends to $0$ as $n \to \infty$.
  \item \textbf{Degree-$(2, 2, 2)$ best-ordering inequalities in dimension $n = 2$.}
  Corollary~\ref{cor:deg222} settles the best-ordering question negatively for every $n \ge 3$ (even for pairwise distinct matrices, via $A^2CBCB$).
  Since every two-matrix word succeeds in dimension $n = 2$, it remains open whether for $m = 3$ and $n = 2$ a word of equal degree $(d, d, d)$ ($d \ge 2$) can strictly exceed $\max_{\pi \in S_3} \uin{A_{\pi(1)}^d A_{\pi(2)}^d A_{\pi(3)}^d}$ over $\mathcal{S}_2^{++}(\R)$ or $\mathcal{H}_2^{++}(\C)$.
  \item \textbf{Complete Lean~4 analytic formalization.}
  While \texttt{Open100.Open075Ext} already supplies \texttt{CertTargetValid} and exact target-dependent quadratic-form certificates for all $13$ thresholds of Table~\ref{tab:certs13} (plus palindrome reduction, Drury's suffix correspondence, real $m = 3$ witnesses, and the $2 \times 2$ algebraic core of Theorem~\ref{thm:ratios}), closing the remaining gap relative to both \texttt{Open100.Open075} and \texttt{Open100.Open075Ext} requires formalizing: the analytic lemmas (Hadamard three-lines, L\"owner--Heinz, Cordes), the operator-norm peeling induction (including \texttt{AltWeights} re-bundling and the algorithmic termination equivalence), the operator-norm extraction bridge via unit-sphere attainment (from \texttt{sqrt\_product\_norm\_le}, \texttt{certTargetValid\_sound}, and \texttt{cor\_deg222\_distinct\_sound}), the functional-calculus identities, matrix norm bounds, projection identity, PSD$\to$SPD limits, and $n > 3$ padding for divergence, the exterior-compound lift of Theorem~\ref{thm:uin}, Proposition~\ref{prop:m3-persist}, the Gaussian-rational $m = 3$ witnesses, the $n = 2$ equal-determinant UIN bridge, and the condition-number realization and optimality bridge for Theorem~\ref{thm:ratios}.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}